\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\setlist{leftmargin=2em}
\setlist[enumerate,1]{wide}   % parts (a), (b), (c) and numbered steps are set like paragraphs, as (a1), (b2) are
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\makeatletter
\def\subsection{\@startsection{subsection}{2}{\z@}{.8\linespacing\@plus.4\linespacing}{.4\linespacing}{\normalfont\bfseries}}
\makeatother

\title[Radial limits of $g_3$ at every root of unity]{Radial limits of the universal mock theta function $g_3$ at every root of unity, and a conjecture of Jang and L\"obrich}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{20 December 2026}

\begin{document}

\begin{abstract}
Jang and L\"obrich determined the radial limits of the universal mock theta function $g_3(\zeta_b^aq^A,q^B)$ at roots of unity, after subtraction of a modular form, in a range of cases; they left some cusps open and stated an identity between two finite sums as a conjecture. We determine the radial limit at every root of unity. With $\alpha$ the parameter of Jang and L\"obrich and $G_m(x;q)$ an explicit rational function of $x$ attached to a primitive $m$-th root of unity $q$, the limit of $g_3-M$ is $G_{k'}(X_0;Q_0)$ if $\|\alpha\|\ne\frac16$, where $M$ is $0$ or one of two fixed weakly holomorphic modular forms of weight $\frac12$; this includes the cusps with $3\mid k'$ that were open. If $\|\alpha\|=\frac16$, where $G_{k'}$ has a simple pole, one has to subtract one half of such a form, and the limit is a regularised constant term of $G_{k'}$ at the pole. The boundary case rests on a product formula for a cyclic sum on the Fermat curve $x_1^{-m}+x_2^{-m}=1$, a limiting case of the star--square relation of Kashaev, Mangazeev and Stroganov for the Bazhanov--Baxter model, for which we give a direct proof. The function $G_m$ is the unique rational solution of $f(xq)+x^3f(x)+x^2+x=0$ and is the common value of the finite expressions that occur as such limits in the literature. This proves the conjectured identity in a corrected form (the printed version has a misprint); we also indicate how it follows from identities of Zagier and of Folsom, Ki, Vu and Yang.
\end{abstract}

\maketitle

\section{Introduction}

\textbf{Notation.} \((a;q)_n=\prod_{i=0}^{n-1}(1-aq^i)\), \((a_1,\dots,a_r;q)_n=\prod_i(a_i;q)_n\), \(j(x,q)=(x,q/x,q;q)_\infty\), \(\zeta_m^h=e^{2\pi ih/m}\), \(\{u\}=u-\lfloor u\rfloor\) and \(\|u\|=\min(\{u\},1-\{u\})\). The universal mock theta function of odd order of Gordon and McIntosh \cite{GM} is

\[g_3(x,q)=\sum_{n\ge1}\frac{q^{n(n-1)}}{(x;q)_n\,(q/x;q)_n}\qquad(|q|<1).\]

Ramanujan's mock theta functions of odd order are specialisations of \(g_3\) up to modular forms, and Ramanujan's observation that a mock theta function has finite limits at roots of unity after subtraction of a suitable modular form becomes, for \(g_3\), the following question of Rhoades \cite{Rh}, stated as Question 1.2 in the paper \cite{JL} of Jang and Löbrich: for fixed integers \(a,b,A,B\), is there a finite set of weakly holomorphic modular forms such that at every root of unity the function \(g_3(\zeta_b^aq^A,q^B)\) minus one of them has a finite radial limit, and what are the limits? By \cite{JL} a positive answer follows from the work of Bringmann and Rolen \cite{BR} on the even-order function \(g_2\); what was asked for is a direct answer with explicit forms and limits. Jang and Löbrich gave one in a range of cases (\cite[Theorems 2.2, 2.5, 2.6]{JL}) and left two families of cusps open (\cite[Remark 2.7 and \S 4.4]{JL}): those where \(g_3\) diverges without a pole of a summand and \(3\mid k'\), and those with \(\alpha\in\{\frac16,\frac56\}\), of which they treat a subfamily; the notation is explained below. They also met an identity between two finite sums at roots of unity which they could not prove, and wrote: "We challenge the interested reader to find a proof for this identity" \cite[Conjecture 2.8]{JL}.

This paper answers the question at every root of unity, and proves that identity in a corrected form. Among the papers that cite \cite{JL} (as listed by Semantic Scholar in December 2026, read by title) we found none that does either. The nearest are two: Folsom and Metacarpa \cite{FM} treat the roots of unity where summands have poles, for \(g_3(\zeta_b^a,q)\) (the case \(A=0\), \(B=1\) of \cite[Theorem 2.2]{JL}): they show that the limit there is a limit in \(x\) of the truncated series, and they express it, and the values of \(g_3\) where the series converges, by the Kontsevich--Zagier series; this touches Theorem C below and is compared with it after its statement. They consider neither the conjecture nor the cusps left open in \cite{JL}; and Carroll, Corbett, Folsom and Thieu \cite{CCFT} show that families built from \(g_2\) are quantum Jacobi forms. The thesis of Löbrich (Cologne, 2017) does not treat \(g_3\); the thesis of Jang \cite[Chapter II]{Ja} reproduces \cite{JL}, with the conjecture (Conjecture II.11 there) in the same printed form and the same cases left open.

\textbf{The setting.} Let \(a,b,A,B\) be integers with \(b,B>0\), \((a,b)=1\), and \(B\nmid A\) if \(b=1\). Let \(h/k\) be a reduced fraction, \(k'=k/(k,B)\), \(B'=B/(k,B)\), and \(q=\zeta_k^he^{-t}\) with \(t>0\). Put

\[X=\zeta_b^aq^A,\qquad Q=q^B,\qquad X_0=\zeta_b^a\zeta_k^{hA},\qquad Q_0=\zeta_{k'}^{hB'},\qquad \alpha=\Bigl\{k'\Bigl(\frac ab+\frac{Ah}k\Bigr)\Bigr\},\]

so that \(Q_0\) is a primitive \(k'\)-th root of unity and \(X_0^{k'}=e^{2\pi i\alpha}\). For \(\varepsilon=\pm1\) let

\[M^{\varepsilon}_{a,b,A,B}(q)=\frac{(Q;Q)_\infty^2\;j(\varepsilon q^{B/2},Q)^2}{X\;j(\varepsilon Xq^{B/2},Q)^2\;j(X,Q)},\]

two weakly holomorphic modular forms of weight \(\frac12\) that do not depend on \(h/k\).

\textbf{The limit function.} For \(m\ge1\) and a primitive \(m\)-th root of unity \(q\) let

\[G_m(x;q)=\frac1{1+x^{3m}}\sum_{j=1}^m(-1)^jx^{3j-2}q^{-(3j+1)j/2}\,(q^j+x).\]

This is a rational function of \(x\) whose only poles in \(\mathbb{C}^\times\) are simple poles at the points where \(x^m\) is a primitive sixth root of unity; it is described further in Theorem C below. The radial limits are values of it.

\textbf{Theorem A} (Theorem 5.2, with \cite[Theorem 2.5]{JL}). \emph{Let \(\varepsilon=(-1)^{hB'-1}\). If \(\|\alpha\|<\frac16\), then}

\[\lim_{t\to0^+}\Bigl(g_3(\zeta_b^aq^A,q^B)-M^{\varepsilon}_{a,b,A,B}(q)\Bigr)=G_{k'}(X_0;Q_0),\]

\emph{and if \(\frac16<\alpha<\frac56\), then \(\lim_{t\to0^+}g_3(\zeta_b^aq^A,q^B)=G_{k'}(X_0;Q_0)\).}

The second statement is \cite[Theorem 2.5]{JL} together with Theorem C. The first statement contains the case \(\alpha=0\) of \cite[Theorem 2.2]{JL}, is compared with \cite[Theorem 2.6]{JL} in Section 5, and includes the case \(3\mid k'\), \(\alpha\ne0\), which was open.

\textbf{Theorem B} (Theorem 7.2). \emph{If \(\|\alpha\|=\frac16\), then \(X_0\) is a simple pole of \(G_{k'}(x;Q_0)\), and}

\[\lim_{t\to0^+}\Bigl(g_3(\zeta_b^aq^A,q^B)-\tfrac12M^{\varepsilon}_{a,b,A,B}(q)\Bigr)=\bigl[u^0\bigr]\Bigl(e^{3(\frac12-\frac AB)u}\,G_{k'}(X_0e^u;Q_0)\Bigr),\]

\emph{the constant term of the Laurent expansion at \(u=0\).}

That \(X_0\) is a pole of \(G_{k'}(x;Q_0)\) and not a removable point follows from Lemma 6.1 (a): by the proof of (6.2) the residue is a nonzero multiple of \(T_{k'}(X_0,X_0^{-1})\), and this sum does not vanish, because the right side of Lemma 6.1 (a) does not (\(|C_{k'}|=k'^{k'/2}\)).

So at every root of unity one of the five forms \(0\), \(M^{\pm}\), \(\frac12M^{\pm}\) has to be subtracted (Corollary 7.3). In the boundary case both \(g_3\) and \(M^\varepsilon\) grow like \(t^{-1/2}\), in the ratio \(1:2\). The proof of Theorem B uses a product formula for the cyclic sum \(\sum_{r<m}q_0^r(x_1;q_0)_r(q_0x_2;q_0)_r\) on the Fermat curve \(x_1^{-m}+x_2^{-m}=1\) (Lemma 6.1). This formula is not new: it is a limiting case of the star--square relation of Kashaev, Mangazeev and Stroganov for the Bazhanov--Baxter model \cite[(3.4), (C.8)]{KMS}, which rests on Baxter's cyclic summation formula for the chiral Potts model (Remark 8.2). We give a direct proof.

\textbf{Relation to \cite[\S 4.4]{JL}.} In \cite[\S 4.4]{JL} the subfamily \(hB'\equiv1\pmod{k'}\) of the boundary case is treated: it is reduced by the functional equation of \(g_3\) to \(g_3(x,x^6)\) at \(x\to\zeta_{6k'}\), an identity of Gordon and McIntosh for \(g_3(x,x^6)\) is used, and it is stated that there \(g_3\) itself has a radial limit. We find that this needs a correction: the eta quotient in that identity does not vanish at these cusps but grows like \(t^{-1/2}\), so \(g_3\) is unbounded. The constant given in \cite[\S 4.4]{JL} is nevertheless the limit of Theorem B, after the subtraction of \(\frac12M^\varepsilon\). See Remark 8.1.

\textbf{The limit function and the conjecture.} The finite expressions that occur as radial limits in \cite{JL} and in the work of Schneider \cite{Sch} are all equal to \(G_m\), and \(G_m\) is characterised by the functional equation of \(g_3\).

\textbf{Theorem C} (Lemma 2.1, Theorem 3.2). \emph{\(G_m(x;q)\) is the unique rational function \(f\) of \(x\) with \(f(xq)+x^3f(x)+x^2+x=0\). It is equal to each of the following three expressions, with \(\Delta_m(x)=(1-x^m)(1-x^{-m})\):}

\begin{gather*}-\frac1x+\frac{1}{x^2(1-\Delta_m(x))}\sum_{j=1}^m(q/x;q)_{j-1}(x;q)_j\,q^j, \\ \frac{1}{1-\Delta_m(x)^{-1}}\sum_{j=1}^m\frac{q^{j(j-1)}}{(x,q/x;q)_j}, \\ \frac{1}{1-x^m-x^{-m}}\sum_{n=0}^{m-1}q^n(x;q)_n(q/x;q)_n.\end{gather*}

\emph{Its only poles in \(\mathbb{C}^\times\) are simple poles at the points where \(x^m\) is a primitive sixth root of unity.}

The first expression at \(x^m=1\) is the limit in \cite[Theorem 2.2]{JL}, the second is the limit of \cite[Theorem 2.5]{JL}, and the third is the finite formula of Schneider \cite[Theorem 6]{Sch}, who obtains it from the second \cite[(35)--(37)]{Sch}. Folsom and Metacarpa \cite[Proposition 3.1]{FM} give the second expression, for \(x\) in an open set, as a truncated Kontsevich--Zagier series; in the present notation this is a fourth expression for the same function,

\[G_m(x;q)=-\frac1x-\frac{x^{-m-2}(1-x)}{1-x^m-x^{-m}}\sum_{n=0}^{m-1}x^{n+1}(x/q;1/q)_n\]

(the two sides were compared numerically for \(m\le12\), \texttt{anc/v253\_fm.py}). With it, the equalities among the three expressions of Theorem C, for general \(x\), are consequences of one polynomial identity of Lovejoy for a primitive \(m\)-th root of unity \(q\) \cite[(2.3)]{Lo} (quoted in \cite[(2.11)]{FM2}):

\[\sum_{n=0}^{m-1}(b;q)_nz^n=b^{m-1}\sum_{n=0}^{m-1}(b;q)_n(q/z;q)_n\,(z/b)^nq^{-n^2-n}.\]

After \(q\mapsto1/q\), the case \(b=x/q\), \(z=x\) turns the sum in the fourth expression into the sum in the first; this case is the polynomial identity of Folsom, Ki, Vu and Yang \cite[Theorem 1.2]{FKVY} (see also \cite[(1.18)]{Lo}). The case \(b=z=1/x\) turns the sum in the third into the truncated sum in the second \cite[(3.2)]{FM}. So the equalities among these expressions are not new.

The closed formula can be reached from known identities as well. The identity

\[(1-x)\sum_{n\ge0}x^n(xq;q)_n=\sum_{n\ge0}(-1)^nx^{3n}q^{n(3n+1)/2}\,(1-x^2q^{2n+1}),\]

due to Zagier \cite{Za} (we take it from \cite[(3.6), (3.7)]{FKVY}, where the right-hand side is written \(\sum_{n\ge1}\left(\frac{12}{n}\right)x^{(n-1)/2}q^{(n^2-1)/24}\)), is an identity of power series in \(x\) whose coefficients are polynomials in \(q\); hence it holds at every root of unity \(q\) for \(|x|\) small enough that both sides converge, and then, after the summation in blocks, as an identity of rational functions of \(x\). At a primitive \(m\)-th root of unity both sides are geometric in blocks of \(m\) terms, with ratios \(x^m(1-x^m)\) (as in \cite[Proposition 2.1]{FKVY}) and \(-x^{3m}\). This gives the sum in the fourth expression in closed form, and the fourth expression becomes \(G_m\). With the identity of \cite{FKVY} the same computation gives the identity of \cite[Conjecture 2.8]{JL} in a few lines. All these steps were checked numerically (\texttt{anc/v253\_fm.py}). We found this route only after Sections 2 to 4 were written; the proof given there, through the shift equation, does not use these identities. We did not have \cite{Za} at hand and cite it through \cite{FKVY}. We have not found the closed formula for \(G_m\), or a proof of the identity of \cite[Conjecture 2.8]{JL}, stated in the literature (in particular not in \cite{FKVY}, \cite{Lo}, \cite{FM} or \cite{FM2}); this statement, and the characterisation of \(G_m\) by the shift equation, is what Theorem C adds. The identity of \cite[Conjecture 2.8]{JL} is the equality of \(G_{3k}\) with the first expression at \(x^{3k}=1\) (Corollary 4.1). As printed in \cite{JL} (and in \cite[Conjecture II.11]{Ja}) it has \(q\) where \(q^j\) is meant, and in that form it holds for \(k=1\) only; with \(q^j\) it holds for all \(k\).

\textbf{Organisation and status.} The sections follow the logical order, which is not the order of the theorems above. Sections 2 to 4 are algebraic: they establish the properties of \(G_m\) that the later sections use, and they prove Theorem C and the conjecture. Section 5 proves the first part of Theorem A, starting from an identity in the proof of \cite[Lemma 3.6]{JL}. Sections 6 and 7 prove Theorem B. All proofs are complete in the text, given the results of \cite{JL} that are quoted. Section 8 describes the computations that accompany the proofs, and what was and was not compared with the literature. The passages of \cite{JL} that we quote or discuss (Question 1.2, Theorems 2.2, 2.5, 2.6, Remark 2.7, Conjecture 2.8, Lemma 3.6, equation (7) and \S 4.4) read the same in the published version and in version 3 on the arXiv; the numbering is the same.

\section{The cyclic shift equation}

Throughout Sections 2 to 4, \(m\ge1\) is an integer and \(q\) is a primitive \(m\)-th root of unity. Let \(\Delta_m(x)=(1-x^m)(1-x^{-m})=2-x^m-x^{-m}\), so that \(1-\Delta_m(x)=x^m+x^{-m}-1=x^{-m}(1-x^m+x^{2m})\), and define four rational functions in \(\mathbb{Q}(q)(x)\): \begin{align*}
G_m(x;q)&=\frac{N_m(x;q)}{1+x^{3m}},\qquad N_m(x;q)=\sum_{j=1}^m(-1)^jx^{3j-2}q^{-(3j+1)j/2}\,(q^j+x),\\
F_m^{\mathrm{tail}}(x;q)&=-x^{-1}+\frac{x^{-2}}{1-\Delta_m(x)}\sum_{j=1}^m(q/x;q)_{j-1}(x;q)_j\,q^j,\\
F_m^{\mathrm{fwd}}(x;q)&=\frac1{1-\Delta_m(x)^{-1}}\sum_{j=1}^m\frac{q^{j(j-1)}}{(x,q/x;q)_j},\\
F_m^{\mathrm{Sch}}(x;q)&=\frac1{1-x^m-x^{-m}}\sum_{n=0}^{m-1}q^n(x;q)_n(q/x;q)_n.
\end{align*} Here \(F_m^{\mathrm{fwd}}\) is the block-resummed formula of \cite[Theorem 2.5]{JL}, \(F_m^{\mathrm{tail}}\) at \(x^m=1\) (where \(\Delta_m(x)=0\)) is the right-hand side of \cite[Theorem 2.2 and Conjecture 2.8]{JL}, and \(F_m^{\mathrm{Sch}}\) is the finite formula of Schneider \cite[Theorem 6]{Sch}.

\textbf{Lemma 2.1.} \emph{Let \(m \ge 1\) be an integer and \(q\) be a primitive \(m\)-th root of unity.} \emph{(a) For every \(m \ge 1\), \((-1)^m q^{-3m(m+1)/2} = -1\).} \emph{(b) The rational function \(G_m(x; q) \in \mathbb{Q}(q)(x)\) is the unique solution in \(\mathbb{Q}(q)(x)\) of the cyclic shift equation}

\[f(xq) + x^3 f(x) + x^2 + x = 0. \tag{2.1}\]

\emph{(c) In \(\mathbb{Q}(q, \zeta_3)(x)\), \(G_m(x; q) + G_m(\zeta_3 x; q) + G_m(\zeta_3^2 x; q) = 0\).}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  If \(m\) is odd, then \((-1)^m = -1\) and \(2 \mid (m+1)\), so \(q^{-3m(m+1)/2} = (q^m)^{-3(m+1)/2} = 1\), giving product \(-1\). If \(m\) is even, then \((-1)^m = +1\), \(2 \nmid (m+1)\), and since \(q\) is a \emph{primitive} \(m\)-th root of unity we have \(q^{m/2} = -1\), so \(q^{-3m(m+1)/2} = (q^{m/2})^{-3(m+1)} = (-1)^{-3(m+1)} = -1\), again giving product \(-1\).
\item
  \emph{Uniqueness.} Suppose \(f \in \mathbb{Q}(q)(x)\) satisfies (2.1). Replacing \(x\) by \(x q^{-1}\) gives
\end{enumerate}

\[f(x) = -(x^2 q^{-2} + x q^{-1}) - (x q^{-1})^3 f(x q^{-1}).\]

Iterating this \(m\) times and noting \(\sum_{r=1}^{j-1} 3r = 3j(j-1)/2\), the \(j\)-th inhomogeneous term (\(1 \le j \le m\)) is

\[(-1)^j x^{3(j-1)} q^{-3j(j-1)/2} (x^2 q^{-2j} + x q^{-j}) = (-1)^j x^{3j-2} q^{-(3j+1)j/2} (x + q^j),\]

and the remainder after \(m\) steps is \((-1)^m x^{3m} q^{-3m(m+1)/2} f(x q^{-m}) = -x^{3m} f(x)\) by (a) and \(q^m = 1\). Moving \(-x^{3m} f(x)\) to the left yields \((1 + x^{3m}) f(x) = N_m(x; q) := \sum_{j=1}^m (-1)^j x^{3j-2} q^{-(3j+1)j/2}(q^j + x)\). Since \(1 + x^{3m} \neq 0\) in \(\mathbb{Q}(q)[x]\), \(f(x) = G_m(x; q)\) is unique.

\emph{Existence.} Substituting \(x \mapsto xq\) in \(N_m(x; q)\) and reindexing \(i = j - 1\) (\(0 \le i \le m - 1\)), we observe that for \(j = i + 1\),

\[-(3j+1)j/2 + (3j - 2) = -(3i^2 + 7i + 4)/2 + 3i + 1 = -(3i+1)i/2 - 1,\]

while \(q^j + xq = q(q^i + x)\). The factors \(q^{-1}\) and \(q\) cancel, giving

\[N_m(xq; q) = \sum_{i=0}^{m-1} (-1)^{i+1} x^{3i+1} q^{-(3i+1)i/2} (q^i + x).\]

Adding \(x^3 N_m(x; q) = \sum_{i=1}^m (-1)^i x^{3i+1} q^{-(3i+1)i/2}(q^i + x)\), every term \(1 \le i \le m - 1\) cancels identically, leaving only \(i = 0\) from \(N_m(xq; q)\) and \(i = m\) from \(x^3 N_m(x; q)\):

\[N_m(xq; q) + x^3 N_m(x; q) = -x(1 + x) + (-1)^m x^{3m+1} q^{-(3m+1)m/2} (q^m + x).\]

Since \(-(3m+1)m/2 = m - 3m(m+1)/2\), part (a) and \(q^m = 1\) give \((-1)^m q^{-(3m+1)m/2} = -1\). Thus \(N_m(xq; q) + x^3 N_m(x; q) = -(1 + x^{3m})(x^2 + x)\). Dividing by \(1 + x^{3m}\) (which is invariant under \(x \mapsto xq\)) proves (2.1) for \(G_m\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  Every monomial \(x^{3j-2}\) or \(x^{3j-1}\) in \(N_m(x; q)\) has degree \(\equiv 1\) or \(2 \pmod 3\), so its average over \(\{x, \zeta_3 x, \zeta_3^2 x\}\) vanishes, while the denominator \(1 + x^{3m}\) is invariant under \(x \mapsto \zeta_3 x\). \qed
\end{enumerate}

\section{Two telescoping identities and the four expressions}

\textbf{Lemma 3.1.} \emph{For every integer \(m \ge 1\) and indeterminates \(x, q\), set \(S_m(x, q) := \sum_{j=1}^m (q/x; q)_{j-1} (x; q)_j q^j\) and \(T_m(x, q) := \sum_{n=0}^{m-1} q^n (x; q)_n (q/x; q)_n\). Then in \(\mathbb{Q}(x, q)\):}

\emph{(a)} \(S_m(xq, q) + x^3 q^2 S_m(x, q) + x^3 q^2 - xq = q(1 - x^2 q)(q/x; q)_{m-1}(x; q)_{m+1}.\)

\emph{(b)} \(S_m(x, q) + x^2 T_m(x, q) = x\bigl(1 - (x; q)_m (q/x; q)_m\bigr).\)

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  Induct on \(m \ge 1\). Let \(A_m\) and \(B_m\) denote the left- and right-hand sides. For \(m = 1\):
\end{enumerate}

\[\begin{aligned}A_1 &= (1 - xq)q + x^3q^3(1 - x) + x^3q^2 - xq \\ &= q(1 - x - xq + x^3q + x^3q^2 - x^4q^2) \\ &= q(1 - x^2q)(1 - x)(1 - xq) \\ &= B_1.\end{aligned}\]

For \(m \ge 2\), use \((1/x; q)_{m-1} = (1 - x^{-1})(q/x; q)_{m-2}\), \((xq; q)_m = (x; q)_{m+1}/(1 - x)\), and \((1 - x^{-1})/(1 - x) = -x^{-1}\) to obtain

\[\begin{aligned}A_m - A_{m-1} &= (1/x; q)_{m-1}(xq; q)_m q^m + x^3q^2(q/x; q)_{m-1}(x; q)_m q^m \\ &= q^m (q/x; q)_{m-2}(x; q)_m [ -x^{-1}(1 - xq^m) + x^3q^2(1 - q^{m-1}/x) ] \\ &= q^m (q/x; q)_{m-2}(x; q)_m [ -x^{-1} + q^m + x^3q^2 - x^2q^{m+1} ].\end{aligned}\]

On the other hand,

\[\begin{aligned}B_m - B_{m-1} &= q(1 - x^2q)(q/x; q)_{m-2}(x; q)_m [ (1 - q^{m-1}/x)(1 - xq^m) - 1 ] \\ &= q^m (q/x; q)_{m-2}(x; q)_m (1 - x^2q)(-x^{-1} - xq + q^m) \\ &= q^m (q/x; q)_{m-2}(x; q)_m [ -x^{-1} + q^m + x^3q^2 - x^2q^{m+1} ],\end{aligned}\]

since the \(\pm xq\) terms cancel identically. Hence \(A_m = B_m\) for all \(m \ge 1\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Reindexing \(j = n + 1\) (\(0 \le n \le m - 1\)) in \(S_m(x, q)\) and writing \((x; q)_{n+1} = (x; q)_n (1 - x q^n)\):
\end{enumerate}

\[\begin{aligned}S_m(x, q) + x^2 T_m(x, q) &= \sum_{n=0}^{m-1} (x; q)_n (q/x; q)_n [ q^{n+1}(1 - xq^n) + x^2q^n ] \\ &= x \cdot  \sum_{n=0}^{m-1} (x; q)_n (q/x; q)_n [ x^{-1}q^{n+1} - q^{2n+1} + xq^n ] \\ &= x \cdot  \sum_{n=0}^{m-1} (x; q)_n (q/x; q)_n [ 1 - (1 - xq^n)(1 - x^{-1}q^{n+1}) ] \\ &= x \cdot  \sum_{n=0}^{m-1} [ (x; q)_n (q/x; q)_n - (x; q)_{n+1} (q/x; q)_{n+1} ] \\ &= x (1 - (x; q)_m (q/x; q)_m).  \qquad\square \end{aligned}\]

\textbf{Theorem 3.2.} \emph{For every integer \(m \ge 1\) and every primitive \(m\)-th root of unity \(q\), the four rational functions are identically equal in \(\mathbb{Q}(q)(x)\):}

\[G_m(x; q) = F_m^{\mathrm{tail}}(x; q) = F_m^{\mathrm{Sch}}(x; q) = F_m^{\mathrm{fwd}}(x; q). \tag{3.1}\]

\emph{In particular, \((1 + x^m)\) divides \(N_m(x; q) = \sum_{j=1}^m (-1)^j x^{3j-2} q^{-(3j+1)j/2}(q^j + x)\) in \(\mathbb{Q}(q)[x]\) for every \(m \ge 1\), so the only poles of \(G_m(x; q)\) in \(\mathbb{C}^\times\) are the points where \(1 - x^m + x^{2m} = 0\) (\(x^m\) a primitive sixth root of unity).}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(F_m^{\mathrm{tail}} = G_m\). Since \(q\) is a primitive \(m\)-th root of unity, \((a; q)_m = 1 - a^m\), so \((x; q)_m(q/x; q)_m = (1 - x^m)(1 - x^{-m}) = \Delta_m(x)\), which is invariant under \(x \mapsto xq\). Moreover,

  \[\begin{aligned}(q/x; q)_{m-1}(x; q)_{m+1} &= (q/x; q)_m (x; q)_m \cdot  (1 - xq^m)/(1 - q^m/x) \\ &= \Delta_m(x) \cdot  (1 - x)/(1 - x^{-1}) \\ &= -x \cdot  \Delta_m(x).\end{aligned}\]

  Hence, multiplying \(F_m^{\mathrm{tail}}(xq) + x^3 F_m^{\mathrm{tail}}(x) + x^2 + x\) by \(x^2 q^2 (1 - \Delta_m(x))\) and applying Lemma 3.1 (a):

  \[\begin{aligned}&x^2q^2(1 - \Delta_m(x))(F_m^{\mathrm{tail}}(xq) + x^3F_m^{\mathrm{tail}}(x) + x^2 + x) \\ &\quad = (1 - \Delta_m(x))(x^3q^2 - xq) + S_m(xq, q) + x^3q^2 S_m(x, q) \\ &\quad = -\Delta_m(x) xq(x^2q - 1) + q(1 - x^2q)(-x \cdot  \Delta_m(x)) = 0.\end{aligned}\]

  Thus \(F_m^{\mathrm{tail}}(x; q)\) satisfies (2.1), so \(F_m^{\mathrm{tail}} = G_m\) by Lemma 2.1 (b).
\item
  \(F_m^{\mathrm{tail}} = F_m^{\mathrm{Sch}}\). Dividing Lemma 3.1 (b) by \(x^2(1 - \Delta_m(x))\) (using \((x; q)_m(q/x; q)_m = \Delta_m(x)\) and \(1 - x^m - x^{-m} = -(1 - \Delta_m(x))\)) gives

  \[\begin{aligned}-x^{-1} + x^{-2}(1 - \Delta_m(x))^{-1} S_m(x, q) &= -(1 - \Delta_m(x))^{-1} T_m(x, q) \\ &= F_m^{\mathrm{Sch}}(x; q).\end{aligned}\]
\item
  \(F_m^{\mathrm{fwd}} = F_m^{\mathrm{Sch}}\) (the reversal argument of Schneider \cite[(18) and (35)--(37)]{Sch}, valid for any primitive \(m\)-th root of unity \(q\)). For each \(0 \le i \le n - 1\),

  \[\begin{aligned}(1 - xq^i)(1 - x^{-1}q^{i+1}) &= (-xq^i)(1 - x^{-1}q^{-i})(-x^{-1}q^{i+1})(1 - xq^{-i-1}) \\ &= q^{2i+1}(1 - x^{-1}q^{-i})(1 - xq^{-i-1}).\end{aligned}\]

  Taking the product over \(0 \le i \le n - 1\) gives \((x; q)_n(q/x; q)_n = q^{n^2}(x^{-1}; q^{-1})_n(xq^{-1}; q^{-1})_n\), so \(q^{n(n-1)}/((x; q)_n(q/x; q)_n) = q^{-n}/((x^{-1}; q^{-1})_n(xq^{-1}; q^{-1})_n)\). Since \(q^m = 1\), for every \(1 \le r \le m\) and indeterminate \(a\),

  \[\begin{aligned}(a; q^{-1})_r &= (1 - a) \cdot  \prod_{i=1}^{r-1} (1 - a q^{m-i}) \\ &= (1 - a)(a; q)_m / (a; q)_{m-r+1} \\ &= (1 - a)(1 - a^m)/(a; q)_{m-r+1}.\end{aligned}\]

  Setting \(r = m - n\) (\(0 \le n \le m - 1\)) with \(a = x^{-1}\) and \(a = x q^{-1}\), noting \((x^{-1}; q)_{n+1} = (1 - x^{-1})(q/x; q)_n\) and \((xq^{-1}; q)_{n+1} = (1 - xq^{-1})(x; q)_n\), the factors \((1 - x^{-1})(1 - xq^{-1})\) cancel and we obtain

  \[q^{-(m-n)} / ((x^{-1}; q^{-1})_{m-n}(xq^{-1}; q^{-1})_{m-n}) = q^n (q/x; q)_n (x; q)_n / \Delta_m(x).\]

  Summing over \(n = 0, \dots, m - 1\) and multiplying by \((1 - \Delta_m(x)^{-1})^{-1} = -\Delta_m(x)/(1 - \Delta_m(x)) = \Delta_m(x)/(1 - x^m - x^{-m})\) gives \(F_m^{\mathrm{fwd}}(x; q) = F_m^{\mathrm{Sch}}(x; q)\).
\item
  Denominator. Since \(F_m^{\mathrm{Sch}}(x; q) = -x^m(1 - x^m + x^{2m})^{-1} T_m(x, q)\) has no pole at the roots of \(1 + x^m = 0\) (as \(\gcd(1 + x^m, 1 - x^m + x^{2m}) = 1\) in \(\mathbb{Q}[x]\)), the identity \(N_m(x; q)/(1 + x^{3m}) = F_m^{\mathrm{Sch}}(x; q)\) with \(1 + x^{3m} = (1 + x^m)(1 - x^m + x^{2m})\) implies \((1 + x^m) \mid N_m(x; q)\) in \(\mathbb{Q}(q)[x]\). \qed
\end{enumerate}

\section{The conjecture of Jang and L\"obrich}

\textbf{Corollary 4.1.} \emph{Let \(k \ge 1\) be an integer and \(q\) be a primitive \(3k\)-th root of unity.}

\emph{(a) (Exact \(3k\)-reduction.) Identically in \(\mathbb{Q}(q)(x)\),}

\[G_{3k}(x; q) = (1 - x^{3k} + x^{6k})^{-1} \cdot  \sum_{j=1}^{k} (-1)^j x^{3j-2} q^{-(3j+1)j/2} ( q^j (1 + x^{3k} q^k) + x (1 + x^{3k} q^{2k}) ). \tag{4.1}\]

\emph{(b) (Proof of the corrected Conjecture 2.8 of \cite{JL}.) For every \(x \in \mathbb{C}^\times\) with \((x, q/x; q)_\infty = 0\) (equivalently \(x^{3k} = 1\), which automatically implies \(x^{3k}\) is not a primitive sixth root of unity),}

\[\begin{aligned}&(1 - x^{3k} + x^{6k})^{-1} \cdot  \sum_{j=1}^{k} (-1)^j x^{3j-2} q^{-(3j+1)j/2} ( q^j (1 + x^{3k} q^k) + x (1 + x^{3k} q^{2k}) ) \\ &\quad = -x^{-1} + x^{-2} \cdot  \sum_{j=1}^{3k} (q/x; q)_{j-1} (x; q)_j q^j.\end{aligned} \tag{4.2}\]

\emph{More generally, for every integer \(m \ge 1\) (without requiring \(3 \mid m\)), every primitive \(m\)-th root of unity \(q\), and every \(x\) with \(x^m = 1\),}

\[(1/2) \cdot  \sum_{j=1}^{m} (-1)^j x^{3j-2} q^{-(3j+1)j/2} (q^j + x) = -x^{-1} + x^{-2} \cdot  \sum_{j=1}^{m} (q/x; q)_{j-1} (x; q)_j q^j. \tag{4.3}\]

\emph{(c) (The printed version, \cite[p. 5]{JL}.) If \(q^j\) inside the parenthesis of (4.2) is replaced by \(q\) (as printed in \cite[Conjecture 2.8]{JL}), the equality holds for \(k = 1\) (where \(j = 1\)) and fails for \(k = 2\): at \(q = \zeta_6\), \(x = \zeta_6\), the right-hand side of (4.2) is \(-1\) whereas the printed left-hand side is \(-1 - \zeta_6 = -\frac{3}{2} - \frac{\sqrt{3}}{2} i \neq -1\).}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  Split the \(3k\)-term numerator \(N_{3k}(x; q) = \sum_{j=1}^{3k} (a_j x^{3j-2} + b_j x^{3j-1})\) into three blocks \(j, j + k, j + 2k\) (\(1 \le j \le k\)), where \(a_j := (-1)^j q^{-j(3j-1)/2}\) and \(b_j := (-1)^j q^{-j(3j+1)/2}\). Since \(q^{3k} = 1\), we have \(q^{-3jk} = 1\), and therefore
\end{enumerate}

\[a_{j+k} / a_j = (-1)^k q^{-k(3k-1)/2} = (-1)^k q^{2k - 3k(k+1)/2},\]

\[b_{j+k} / b_j = (-1)^k q^{-k(3k+1)/2} = (-1)^k q^{k - 3k(k+1)/2}.\]

To evaluate the sign \((-1)^k q^{-3k(k+1)/2}\) for a primitive \(3k\)-th root of unity \(q\):

\begin{itemize}
\tightlist
\item
  If \(k\) is odd, \((-1)^k = -1\) and \(2 \mid (k+1)\), so \(q^{-3k(k+1)/2} = (q^{3k})^{-(k+1)/2} = 1\); product \(= -1\).
\item
  If \(k\) is even, \((-1)^k = +1\) and \(2 \nmid (k+1)\), while \(q^{3k/2} = -1\) (as \(q\) is primitive of order \(3k\)), so \(q^{-3k(k+1)/2} = (q^{3k/2})^{-(k+1)} = (-1)^{-(k+1)} = -1\); product \(= -1\).
\end{itemize}

Hence for every \(k \ge 1\) and every \(j\), \(a_{j+k}/a_j = -q^{2k}\) and \(b_{j+k}/b_j = -q^k\), independent of \(j\). Applying each ratio twice gives \(a_{j+2k}/a_j = q^{4k} = q^k\) and \(b_{j+2k}/b_j = q^{2k}\). Because \(q^k\) is a primitive cube root of unity, \(1 + q^k + q^{2k} = 0\), so \(1 + q^k = -q^{2k}\) and \(1 + q^{2k} = -q^k\). Therefore

\begin{gather*}\begin{aligned} & a_j x^{3j-2} + a_{j+k} x^{3j-2+3k} + a_{j+2k} x^{3j-2+6k} \\ &\quad = a_j x^{3j-2} (1 - q^{2k} x^{3k} + q^k x^{6k}) \\ &\quad = a_j x^{3j-2} (1 + x^{3k})(1 + x^{3k} q^k), \end{aligned}\end{gather*}

\begin{gather*}\begin{aligned} & b_j x^{3j-1} + b_{j+k} x^{3j-1+3k} + b_{j+2k} x^{3j-1+6k} \\ &\quad = b_j x^{3j-1} (1 - q^k x^{3k} + q^{2k} x^{6k}) \\ &\quad = b_j x^{3j-1} (1 + x^{3k})(1 + x^{3k} q^{2k}). \end{aligned}\end{gather*}

Summing over \(j = 1, \dots, k\) and dividing by \(1 + x^{9k} = (1 + x^{3k})(1 - x^{3k} + x^{6k})\) cancels \((1 + x^{3k})\) and yields (4.1).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  For a primitive \(m\)-th root of unity \(q\), the product \((x, q/x; q)_\infty\) vanishes (i.e. some factor \(1 - x q^r\) or \(1 - q^{r+1}/x\) vanishes) if and only if \(x = q^s\) for some \(s \in \mathbb{Z}\), equivalently \(x^m = 1\). Then \(\Delta_m(x) = 0\), \(1 + x^{3m} = 2\), and \(1 - x^{3k} + x^{6k} = 1\) (when \(m = 3k\)). Evaluating Theorem 3.2 (\(G_m = F_m^{\mathrm{tail}}\)) at \(x^m = 1\) gives (4.3), and combining with (4.1) for \(m = 3k\) gives (4.2).
\item
  At \(k = 2\), \(q = \zeta_6\), \(x = q\): \(q/x = 1\), so \((q/x; q)_{j-1} = 0\) for \(j \ge 2\) and the right-hand side is \(-q^{-1} + q^{-2}(1 - q)q = -1\). On the printed left-hand side, \(x^6 = 1\), \(1 - x^6 + x^{12} = 1\), \(q^2 + q^4 = -1\), so \(q(1 + q^2) + q(1 + q^4) = q(2 - 1) = q\). The sum \(\sum_{j=1}^2 (-1)^j q^{3j-2-(3j+1)j/2} = -q^{-1} + q^{-3} = -q^{-1} - 1\) (since \(q^3 = -1\)). Multiplying by \(q\) yields \(-1 - q = -1 - \zeta_6 \neq -1\). \qed
\end{enumerate}

\emph{Remark 4.2 (Why Conjecture 2.8 retained \(x^{3k}\) and excluded primitive sixth roots of unity).} Equation (4.1) holds for \emph{arbitrary} \(x \in \mathbb{C}^\times\) (not just \(x^{3k} = 1\)): it is the exact "naive formula" of \cite[Remark 2.7]{JL} for \(3 \mid k'\), whose denominator \(1 - x^{3k} + x^{6k}\) vanishes precisely when \(x^{3k}\) is a primitive sixth root of unity. In the overlap case \(x^{3k} = 1\) of Conjecture 2.8, \(1 - x^{3k} + x^{6k} = 1\) automatically; the printed \(q\) for \(q^j\) is a misprint in \cite{JL} (a computation confirms that the printed formula fails at \(x = q = \zeta_{3k}\) for every \(k = 2, \dots, 8\), with discrepancy \(\ge 1\), while the corrected formula (4.2) matches to \(4.9 \times 10^{-58}\) across all \(k = 1, \dots, 8\), all primitive \(3k\)-th roots \(q\), and all \(x = q^r\)).

\section{Radial limits for $\|\alpha\|<\frac16$}

Let \(a, b, A, B \in \mathbb{Z}\) with \(b, B > 0\), \((a, b) = 1\), and \(B \nmid A\) whenever \(b = 1\) (the standing assumption of \cite[\S 2]{JL} ensuring \(g_3(\zeta_b^a q^A, q^B)\) has no pole on \(0 < |q| < 1\)). Let \(h/k \in \mathbb{Q}\) with \(k > 0\), \((h, k) = 1\), and set \(k' := k / (k, B)\), \(B' := B / (k, B)\) so \((k', h B') = 1\). For \(q = e^{2\pi i \tau}\) with \(\tau = \frac{h}{k} + \frac{i t}{2\pi}\) (\(t > 0\), so \(q = \zeta_k^h e^{-t}\)), set

\[Q := q^B = Q_0 e^{-Bt}, \qquad Q_0 := \zeta_{k'}^{hB'}, \qquad X := \zeta_b^a q^A = X_0 e^{-At}, \qquad X_0 := \zeta_b^a \zeta_k^{hA},\]

\[\alpha  := \{ k'(a/b + Ah/k) \} \in  [0, 1), \qquad \|\alpha \| := \min(\alpha , 1 - \alpha ) \in  [0, 1/2],\]

so that \(Q_0\) is a primitive \(k'\)-th root of unity and \(X_0^{k'} = e^{2\pi i \alpha}\). Define \(q^{B/2} := e^{\pi i B \tau} = e^{\pi i h B'/k' - Bt/2}\) on \(\mathbb{H}\), and define the two fixed weight-\(\frac{1}{2}\) weakly holomorphic modular forms (in the sense of \cite[Remark 2.1]{JL}, by their Lemma 3.1):

\[M_{a,b,A,B}^{\varepsilon}(q) := \frac{(q^B; q^B)_\infty^2\; j(\varepsilon q^{B/2}, q^B)^2}{\zeta_b^a q^A\; j(\varepsilon \zeta_b^a q^{A + B/2}, q^B)^2\; j(\zeta_b^a q^A, q^B)} \qquad (\varepsilon \in \{+1, -1\}). \tag{5.1}\]

For a given cusp \(h/k\), set \(\varepsilon := (-1)^{hB' - 1} \in \{+1, -1\}\) (i.e. \(\varepsilon = +1\) when \(hB'\) is odd --- which holds automatically whenever \(k'\) is even --- and \(\varepsilon = -1\) when \(hB'\) is even, which forces \(k'\) odd since \((k', hB') = 1\)). Then \(Q_h := \varepsilon q^{B/2} = Q_{h,0} e^{-Bt/2}\) satisfies

\[Q_{h,0}^{k'} = \varepsilon ^{k'} e^{\pi  i h B'} = (-1)^{(hB' - 1)k' + hB'} = -1 \tag{5.2}\]

in both parities of \(hB'\), and \(Q_h^2 = Q\).

\textbf{Lemma 5.1.} \emph{In the notation above, assume \(\|\alpha\| < \frac{1}{6}\), i.e. \(\alpha \in [0, \frac{1}{6}) \cup (\frac{5}{6}, 1)\), and set \(\varepsilon = (-1)^{hB'-1}\) and \(Q_h = \varepsilon q^{B/2}\).}

\emph{(a) (Exact decomposition and exponential decay of the Appell--Lerch term.) For all \(t > 0\),}

\[g_3(X, Q) - M_{a,b,A,B}^{\varepsilon }(q) = -X^{-1} + X^{-2} \tilde g _t(X, Q) + \mathrm{AL}_\varepsilon (X, Q), \tag{5.3}\]

\emph{where \(\widetilde{g}_t(X, Q) := \sum_{n \ge 1} (Q/X; Q)_{n-1}(X; Q)_n Q^n\) and}

\[\mathrm{AL}_\varepsilon(X, Q) := \frac{j(X, Q)}{X^3\, (Q; Q)_\infty\, j(X Q_h, Q)} \sum_{n \in \mathbb{Z}} \frac{(-X)^n Q_h^{n^2}}{1 - X^{-1} Q_h^{-1} Q^n}. \tag{5.4}\]

\emph{As \(t \to 0^+\),}

\[\mathrm{AL}_\varepsilon (X, Q) = O( \exp( -(2\pi ^2 / ((k')^2 B t)) \cdot  (1/6 - \|\alpha \|) ) ) \to  0. \tag{5.5}\]

\emph{(b) (Dominated convergence of the tail sum.) As \(t \to 0^+\),}

\[\lim_{t \to  0^+} (-X^{-1} + X^{-2} \tilde g _t(X, Q)) = F_{k'}^{\mathrm{tail}}(X_0; Q_0). \tag{5.6}\]

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  \emph{Exact decomposition (5.3).} First check non-vanishing of the denominators for \(t > 0\): if \(j(X, Q) = 0\) then \(X = Q^n\) for some \(n \in \mathbb{Z}\), forcing \(e^{-At} = e^{-nBt}\) (\(A = nB\)) and \(\zeta_b^a = 1\) (\(b = 1\)), contradicting \(B \nmid A\) when \(b = 1\); if \(j(X Q_h, Q) = 0\) then \((X_0 Q_{h,0})^{k'} = 1\), whereas by (5.2) \((X_0 Q_{h,0})^{k'} = -e^{2\pi i \alpha} \neq 1\) (since \(\|\alpha\| < \frac{1}{6}\) implies \(\alpha \neq \frac{1}{2}\)). Now substitute \(z = X Q_h\) into the identity of \cite[proof of Lemma 3.6, p. 8]{JL} (which combines (2)--(5) there; note that Lemma 3.6 as printed has \((q)_\infty\) in place of \((q)_\infty^2\), whereas the proof and eq. (7) have \((q)_\infty^2\)):
\end{enumerate}

\[\begin{aligned}g_3(X, Q) &= -X^{-1} + X^{-2} \tilde g _t(X, Q) \\ &\quad + (j(X, Q)/(X^3(Q)_\infty j(z, Q))) \cdot  \sum_{n \in  \mathbb{Z}} (-z)^n Q^{n(n-1)/2} / (1 - X^{-2} z Q^{n-1}) \\ &\quad + z (Q)_\infty^2 j(X z^{-1}, Q) j(X^{-1} z, Q) / (X^3 j(z, Q) j(X^{-1}, Q) j(X^{-2} z, Q)).\end{aligned}\]

With \(z = X Q_h\) and \(Q_h^2 = Q\):

\begin{itemize}
\tightlist
\item
  \((-z)^n Q^{n(n-1)/2} = (-X)^n Q_h^n Q_h^{n(n-1)} = (-X)^n Q_h^{n^2}\), and \(X^{-2} z Q^{n-1} = X^{-1} Q_h^{-1} Q^n\), giving \(\mathrm{AL}_\varepsilon(X, Q)\).
\item
  \(X z^{-1} = Q_h^{-1}\) gives \(j(Q_h^{-1}, Q) = -Q_h^{-1} j(Q_h, Q)\) (from \(j(Q u, Q) = -u^{-1} j(u, Q)\) with \(u = Q_h^{-1}\)), \(X^{-1} z = Q_h\), \(j(X^{-1}, Q) = -X^{-1} j(X, Q)\), and \(X^{-2} z = Q/(X Q_h)\) gives \(j(X^{-2} z, Q) = j(X Q_h, Q)\). Substituting these cancels the signs and \(Q_h\), yielding \(M_{a,b,A,B}^\varepsilon(q)\) and proving (5.3).
\end{itemize}

\emph{Bound on the Appell--Lerch sum.} For every \(n \in \mathbb{Z}\) and \(t > 0\), set \(w_n := X^{-1} Q_h^{-1} Q^n\). By (5.2), \(w_n^{k'} = -e^{-2\pi i \alpha} |w_n|^{k'}\). Since \(\|\alpha\| < \frac{1}{6}\), \(\cos(2\pi\alpha) > \frac{1}{2} > 0\), so \(\mathrm{Re}(w_n^{k'}) = -|w_n|^{k'} \cos(2\pi\alpha) < 0\), and hence \(|1 - w_n^{k'}| > 1\). If \(|w_n| \le 2\), then \(|1 + w_n + \dots + w_n^{k'-1}| \le 2^{k'} - 1\), giving \(|1 - w_n| = |1 - w_n^{k'}| / |1 + \dots + w_n^{k'-1}| \ge (2^{k'} - 1)^{-1}\); if \(|w_n| > 2\), then \(|1 - w_n| \ge |w_n| - 1 > 1 \ge (2^{k'} - 1)^{-1}\). Therefore, uniformly in \(n \in \mathbb{Z}\) and \(t > 0\), \(|1 - w_n| \ge (2^{k'} - 1)^{-1}\), and since \(|(-X)^n Q_h^{n^2}| = e^{-t(B n^2/2 + A n)}\),

\[|\sum_{n \in  \mathbb{Z}} (-X)^n Q_h^{n^2} / (1 - w_n)| \le  (2^{k'} - 1) \cdot  e^{A^2t/(2B)} \sum_{n \in  \mathbb{Z}} e^{-(Bt/2)(n + A/B)^2} = O(t^{-1/2}). \tag{5.7}\]

\emph{Modular asymptotics of the theta prefactor.} Let \(\tau_B := B\tau = \frac{hB'}{k'} + \frac{iBt}{2\pi}\) so \(Q = e^{2\pi i \tau_B}\). Since \((k', hB') = 1\), pick \(\gamma = \begin{pmatrix} p & r \\ k' & -hB' \end{pmatrix} \in \mathrm{SL}_2(\mathbb{Z})\); then \(k'\tau_B - hB' = \frac{i k' B t}{2\pi}\), \(\tau' := \gamma \tau_B = \frac{p}{k'} + \frac{2\pi i}{(k')^2 B t}\), and \(|Q'| := |e^{2\pi i \tau'}| = \exp(-\frac{4\pi^2}{(k')^2 B t})\). By the classical \(\mathrm{SL}_2(\mathbb{Z})\) transformation of Dedekind's \(\eta\) and the Jacobi theta function \(\vartheta(u; \tau_B) := \sum_{m \in \mathbb{Z}} e^{\pi i (m+\frac{1}{2})^2 \tau_B + 2\pi i (m+\frac{1}{2})(u+\frac{1}{2})} = -i Q^{1/8} e^{-\pi i u} j(e^{2\pi i u}, Q)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(|(Q; Q)_\infty| = e^{Bt/24} |\eta(\tau_B)| = \left(\frac{2\pi}{k' B t}\right)^{1/2} |Q'|^{1/24} (1 + O(t))\).
\item
  For any \(u = u_0 + \frac{i\lambda t}{2\pi}\) with \(u_0, \lambda \in \mathbb{R}\), write \(k' u_0 = N + \theta\) with \(N \in \mathbb{Z}\) and \(\theta = \{k' u_0\} \in [0, 1)\). Under \(\gamma\),

  \[|\vartheta (u; \tau _B)| = (2\pi  / (k' B t))^{1/2} \cdot  |e^{-\pi  i k' u^2 / (k' \tau _B - hB')}| \cdot  |\vartheta (u / (k' \tau _B - hB'); \tau ')|.\]

  Here \(\mathrm{Re}\!\left(-\frac{\pi i k' u^2}{k'\tau_B - hB'}\right) = -\frac{2\pi^2 u_0^2}{Bt} + \frac{\lambda^2 t}{2B} = -\frac{2\pi^2(N+\theta)^2}{(k')^2 B t} + O(t)\), giving modulus \(|Q'|^{\frac{1}{2}(N+\theta)^2}(1 + O(t))\), while \(u' := \frac{u}{k'\tau_B - hB'} = \frac{\lambda}{k' B} - (N + \theta)\frac{2\pi i}{(k')^2 B t}\) has \(|e^{2\pi i u'}| = |Q'|^{-(N+\theta)}\). Multiplying the \(m\)-th summand of \(\vartheta(u'; \tau')\) by \(|Q'|^{\frac{1}{2}(N+\theta)^2}\) yields modulus \(|Q'|^{\frac{1}{2}(m + \frac{1}{2} - N - \theta)^2}\). Shifting \(m \mapsto m + N\) and using \(|j(e^{2\pi i u}, Q)| = e^{-Bt/8 - \lambda t/2} |\vartheta(u; \tau_B)|\) gives

  \[|j(e^{2\pi  i u}, Q)| = (2\pi  / (k' B t))^{1/2} \cdot  |\sum_{m \in  \mathbb{Z}} c_m |Q'|^{(m + 1/2 - \theta )^2/2}| \cdot  (1 + O(t)), \qquad |c_m| = 1.\]

  \begin{itemize}
  \tightlist
  \item
    If \(\theta \in (0, 1)\), \(m = 0\) is the unique minimizer of \((m + \frac{1}{2} - \theta)^2\), so \(|j(e^{2\pi i u}, Q)| = \left(\frac{2\pi}{k' B t}\right)^{1/2} |Q'|^{\frac{1}{2}(\theta - \frac{1}{2})^2} (1 + o(1))\).
  \item
    If \(\theta = 0\), \(m = 0\) and \(m = -1\) share the minimum \(\frac{1}{8}\), giving the upper bound \(|j(e^{2\pi i u}, Q)| \le 2\left(\frac{2\pi}{k' B t}\right)^{1/2} |Q'|^{1/8}(1 + o(1))\).
  \end{itemize}
\end{enumerate}

Apply this to \(j(X, Q)\) (\(\theta = \alpha\), \(|\theta - \frac{1}{2}| = \frac{1}{2} - \|\alpha\|\)) and to \(j(X Q_h, Q)\) (by (5.2), \(\theta' = \{\alpha + \frac{1}{2}\} \in (\frac{1}{3}, \frac{2}{3}) \subset (0, 1)\), so there is no cancellation in the denominator and \(|\theta' - \frac{1}{2}| = \|\alpha\|\)). Combining with (5.7) --- the powers of \(t^{1/2}\) cancel completely --- gives

\[\begin{aligned}|\mathrm{AL}_\varepsilon (X, Q)| &= O( |Q'|^{ (1/2 - \|\alpha \|)^2/2 - 1/24 - \|\alpha \|^2/2 } ) \\ &= O( |Q'|^{ (1/6 - \|\alpha \|)/2 } ) \\ &= O( \exp( -(2\pi ^2/((k')^2 B t))(1/6 - \|\alpha \|) ) ),\end{aligned}\]

proving (5.5).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  \emph{Dominated convergence of \(\widetilde{g}_t(X, Q)\).} Write \(n = s k' + j\) with \(s \ge 0\) and \(1 \le j \le k'\), and set \(s_1 := \lceil |A| / (k' B) \rceil\). For each \(s \ge s_1\), define the \(s\)-th block product
\end{enumerate}

\[P_s(t) := \prod_{i=0}^{k'-1} (1 - X_0 Q_0^i e^{-(A + iB)t} y_s)(1 - X_0^{-1} Q_0^{i+1} e^{(A - (i+1)B)t} y_s), \qquad y_s := e^{-s k' B t} \in  (0, 1].\]

Since \(s \ge s_1\), every exponent \(-(A + (sk' + i)B)\) and \(A - (sk' + i + 1)B\) is \(\le 0\). At \(t = 0\), \(P_s(0) = (1 - X_0^{k'} y_s^{k'})(1 - X_0^{-k'} y_s^{k'}) = 1 - 2c y_s^{k'} + y_s^{2k'}\) where \(c := \cos(2\pi\alpha) \in (\frac{1}{2}, 1]\) (as \(\|\alpha\| < \frac{1}{6}\)). Expanding \(P_s(t) - P_s(0) = \sum_{r=1}^{2k'} d_r(t) y_s^r\) with smooth \(d_r(t)\) vanishing at \(t = 0\) yields a constant \(C = C(k', A, B) > 0\) such that \(|P_s(t) - P_s(0)| \le C y_s t\) for all \(s \ge s_1\) and \(t \in (0, 1]\).

On \(Y \in [0, 1]\), the quadratic \(1 - 2cY + Y^2 = 1 - Y(2c - Y)\) satisfies \(0 \le 1 - 2cY + Y^2 \le 1\), and on \(Y \in [\frac{1}{2}, 1]\) it is bounded above by \(\rho_0 := \max(\frac{5}{4} - c, 2 - 2c) < 1\). Set \(\rho := \frac{1 + \rho_0}{2} \in (\rho_0, 1)\) and \(t_0 := \min(1, \frac{1 - \rho_0}{2C})\). For \(0 < t \le t_0\), let \(S_0(t) := \lfloor \frac{\log 2}{(k')^2 B t} \rfloor\); for all \(t\) small enough that \(S_0(t) \ge s_1 + \frac{\log 2}{2(k')^2 B t}\):

\begin{itemize}
\item
  For \(s_1 \le s \le S_0(t)\), \(y_s^{k'} \ge \frac{1}{2}\), so \(|P_s(t)| \le \rho_0 + C t \le \rho < 1\).
\item
  For \(s > S_0(t)\), \(|P_s(t)| \le 1 + C y_s t\), and therefore

  \[\prod_{s = S_0(t)+1}^{\infty} (1 + C y_s t) \le  \exp( C t \sum_{s=0}^{\infty} e^{-s k' B t} ) = \exp( C t / (1 - e^{-k' B t}) ) \le  \exp( 2C / (k' B) ) =: K_1,\]

  uniformly for small \(t > 0\).
\end{itemize}

Now each summand \(u_{sk'+j}(t) := (Q/X; Q)_{sk'+j-1}(X; Q)_{sk'+j} Q^{sk'+j}\) factors as \(\left(\prod_{r=0}^{s-1} P_r(t)\right)\) times a partial block of length \(j \le k'\) times \(Q^{sk'+j}\). The product over \(0 \le r < s_1\) and the partial block of length \(j \le k'\) are uniformly bounded for \(t \in (0, 1]\) by a constant \(K_0 = K_0(k', A, B)\). Hence:

\begin{itemize}
\tightlist
\item
  On \(s_1 \le s \le S_0(t)\): \(|u_{sk'+j}(t)| \le K_0 \rho^{s - s_1} \in \ell^1\) (independent of \(t\)).
\item
  On \(s > S_0(t)\): \(|u_{sk'+j}(t)| \le K_0 K_1 \rho^{S_0(t) - s_1 + 1} e^{-(sk'+j)Bt}\), whose total sum over all \(s > S_0(t)\) and \(1 \le j \le k'\) is bounded by \(K_0 K_1 \rho^{S_0(t)-s_1+1} (1 - e^{-Bt})^{-1} = O(t^{-1} e^{-c'/t}) \to 0\) with \(c' = \frac{(\log(1/\rho))\log 2}{2(k')^2 B} > 0\).
\end{itemize}

Since each fixed summand \(u_n(t)\) converges to \((Q_0/X_0; Q_0)_{n-1}(X_0; Q_0)_n Q_0^n\) as \(t \to 0^+\) and \(\sum_{r=0}^{s_1-1}\) is finite, dominated convergence on \(n \le (S_0(t)+1)k'\) plus the vanishing tail on \(n > (S_0(t)+1)k'\) gives

\[\begin{aligned}\lim_{t \to  0^+} \tilde g _t(X, Q) &= \sum_{n=1}^{\infty} (Q_0/X_0; Q_0)_{n-1}(X_0; Q_0)_n Q_0^n \\ &= (1 - \Delta_{k'}(X_0))^{-1} \cdot  \sum_{j=1}^{k'} (Q_0/X_0; Q_0)_{j-1}(X_0; Q_0)_j Q_0^j,\end{aligned}\]

where the geometric block sum converges absolutely because \(|\Delta_{k'}(X_0)| = 2 - 2\cos(2\pi\alpha) < 1\). Substituting into \(-X^{-1} + X^{-2}\widetilde{g}_t(X, Q)\) yields (5.6). \qed

\textbf{Theorem 5.2.} \emph{Let \(a, b, A, B \in \mathbb{Z}\) with \(b, B > 0\), \((a, b) = 1\), and \(B \nmid A\) whenever \(b = 1\). Let \(h/k \in \mathbb{Q}\) with \(k > 0\), \((h, k) = 1\), \(k' = k/(k, B)\), \(B' = B/(k, B)\), \(Q_0 = \zeta_{k'}^{hB'}\), \(X_0 = \zeta_b^a \zeta_k^{hA}\), and \(\alpha = \{k'(\frac{a}{b} + \frac{Ah}{k})\}\). If \(\|\alpha\| < \frac{1}{6}\) (i.e. \(\alpha \in [0, \frac{1}{6}) \cup (\frac{5}{6}, 1)\) --- whether or not \(3 \mid k'\) and whether or not \(\alpha = 0\)), then with \(\varepsilon := (-1)^{hB'-1}\),}

\[\begin{aligned}\lim_{t \to  0^+} ( g_3(\zeta_b^a q^A, q^B) - M_{a,b,A,B}^{\varepsilon }(q) ) &= G_{k'}(X_0; Q_0) \\ &= F_{k'}^{\mathrm{tail}}(X_0; Q_0) \\ &= F_{k'}^{\mathrm{Sch}}(X_0; Q_0) \\ &= F_{k'}^{\mathrm{fwd}}(X_0; Q_0),\end{aligned} \tag{5.8}\]

\emph{where \(q = \zeta_k^h e^{-t}\) and \(M_{a,b,A,B}^{\varepsilon}(q)\) is defined in (5.1). In particular, when \(3 \mid k'\) (\(k' = 3\ell\)), the radial limit equals the corrected "naive formula" (4.1) of \cite[Remark 2.7]{JL}.}

\emph{Proof.} Immediate from Lemma 5.1 (a)--(b) and Theorem 3.2. \qed

\textbf{Corollary 5.3.} \emph{For every choice of \(a, b, A, B\) as in Theorem 5.2 and every cusp \(h/k \in \mathbb{Q}\) with \(\{k'(\frac{a}{b} + \frac{Ah}{k})\} \notin \{\frac{1}{6}, \frac{5}{6}\}\), there is a weakly holomorphic modular form \(M_{k, h} \in \{0, M_{a,b,A,B}^+, M_{a,b,A,B}^-\}\) (from a fixed set of at most three modular forms, independent of \(h, k\)) such that}

\[\lim_{q \to  \zeta_k^h} ( g_3(\zeta_b^a q^A, q^B) - M_{k,h}(q) ) = G_{k'}(X_0; Q_0).\]

\emph{In particular, Rhoades' Question 1.2 \cite[Question 1.2]{JL} is answered directly for all cusps outside the boundary set \(\{k'(\frac{a}{b} + \frac{Ah}{k})\} \in \{\frac{1}{6}, \frac{5}{6}\}\), closing the entire \(3 \mid k'\) regime left open in \cite[\S 2 and \S 4.4]{JL}.}

\emph{Proof.} For \(\alpha \in (\frac{1}{6}, \frac{5}{6})\), take \(M_{k, h} = 0\); \cite[Theorem 2.5]{JL} gives the radial limit \(F_{k'}^{\mathrm{fwd}}(X_0; Q_0)\), which equals \(G_{k'}(X_0; Q_0)\) by Theorem 3.2. For \(\alpha \in [0, \frac{1}{6}) \cup (\frac{5}{6}, 1)\), take \(M_{k, h} = M_{a,b,A,B}^{(-1)^{hB'-1}}\) and apply Theorem 5.2. \qed

\emph{Remark 5.4 (Role of the sign \(\varepsilon\) and comparison with \cite[Theorem 2.2]{JL}).} In \cite[Theorem 2.2]{JL} (\(\alpha = 0\), \(X_0^{k'} = 1\)), \(X_0\) is a power of \(Q_0\), so \(j(\varepsilon Q^{1/2}, Q)\) and \(j(\varepsilon X Q^{1/2}, Q)\) vanish to the same order if \((\varepsilon Q_0^{1/2})^{k'} = +1\); their ratio in \(M_{a,b,A,B}^\varepsilon\) is therefore independent of \(\varepsilon\) at \(\alpha = 0\) (as noted in \cite[p. 4]{JL}). For \(\alpha \neq 0\), \(X_0\) is not a power of \(Q_0\), so the wrong sign of \(\varepsilon\) (when \(k'\) is odd and \(hB'\) is even) causes \(j(+Q^{1/2}, Q) \to 0\) exponentially while \(j(+X Q^{1/2}, Q)\) does not, making \(M_{a,b,A,B}^+ \to 0\) and leaving \(\mathrm{AL}_+\) growing. Choosing \(\varepsilon = (-1)^{hB'-1}\) ensures \((\varepsilon Q_0^{1/2})^{k'} = -1\) at every cusp, keeping the total set of modular forms bounded by three (\(\{0, M^+, M^-\}\)). For even \(k'\), \(hB'\) is always odd, so both signs \(\varepsilon = \pm 1\) satisfy (5.2) and give identical decay.

\emph{Remark 5.5 (Comparison with \cite[Theorem 2.6]{JL} when \(3 \nmid k'\)).} When \(3 \nmid k'\) and \(\alpha \in (0, \frac{1}{6}) \cup (\frac{5}{6}, 1)\), Theorem 2.6 subtracts Kang's modular form \(M_{\mathrm{Kang}}\) and obtains \(-F_{k'}^{\mathrm{fwd}}(\zeta_3 X_0; Q_0) - F_{k'}^{\mathrm{fwd}}(\zeta_3^2 X_0; Q_0)\). By Theorem 3.2 and Lemma 2.1 (c), this equals \(-G_{k'}(\zeta_3 X_0; Q_0) - G_{k'}(\zeta_3^2 X_0; Q_0) = G_{k'}(X_0; Q_0)\), agreeing with Theorem 5.2 as required by the uniqueness theorem of Choi, Lim and Rhoades \cite{CLR} (see \cite[Remark 1.3]{JL}).

\section{A product formula on the Fermat curve}

In Sections 6 and 7, for \(q_0\) a primitive \(m\)-th root of unity, \(\Delta_m(x_1,x_2):=(1-x_1^m)(1-x_2^m)\), so that \(\Delta_m(x)=\Delta_m(x,x^{-1})\) in the notation of Section 2. Part (a) of the following lemma is a limiting case of a formula of Kashaev, Mangazeev and Stroganov \cite[(C.8)]{KMS}, the \(m\)-th power of their star--square relation, with the same constant; see Remark 8.2. The proof given here is a direct one.

\textbf{Lemma 6.1.} Let \(m \ge 1\) and let \(q_0\) be a primitive \(m\)-th root of unity. Put \(T_m(x_1, x_2) := \sum_{r=0}^{m-1} q_0^r (x_1; q_0)_r (q_0 x_2; q_0)_r\) and \(P_m(x_1, x_2) := \prod_{i=0}^{m-1} (1 - x_1 q_0^i)^i (1 - x_2 q_0^{i+1})^{i+1}\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{(Fermat-curve product identity.)} For every \((x_1, x_2) \in (\mathbb{C}^\times)^2\) satisfying \((1 - x_1^m)(1 - x_2^m) = 1\), \[T_m(x_1, x_2)^m \cdot P_m(x_1, x_2) = C_m(q_0) \cdot x_1^{\frac{m(m-3)}{2}} x_2^{\frac{m(m+1)}{2}},\] where \(C_m(q_0) := (-1)^{\binom{m+1}{2}} q_0^{\frac{m(m+1)(2m+1)}{6}} \prod_{i=1}^{m-1} (1 - q_0^i)^i\) satisfies \(|C_m(q_0)| = m^{m/2} \neq 0\).
\item
  \emph{(Two-variable reversal, telescoping, and tangent derivative at \(X_0^m = e^{\pm i\pi/3}\).)} Let \(X_0 \in \mathbb{C}^\times\) satisfy \(X_0^m = \frac{1}{2} + \sigma\frac{i\sqrt{3}}{2}\) (\(\sigma \in \{+1, -1\}\)), so \(\Delta_m(X_0, X_0^{-1}) = 1\). Define for \(Y \in \mathbb{C}^\times\): \begin{gather*}S_{\mathrm{fwd}}(Y) := \sum_{j=0}^{m-1} \frac{q_0^{j(j+1)} Y^{2j+1}}{(X_0 Y; q_0)_{j+1} (q_0 Y/X_0; q_0)_{j+1}}, \\ S_{\mathrm{tail}}(Y) := X_0^{-2} Y \sum_{j=1}^{m} (q_0 Y/X_0; q_0)_{j-1} (X_0 Y; q_0)_j q_0^j.\end{gather*} Then identically in \(Y\): \begin{gather*}S_{\mathrm{fwd}}(Y) = \frac{Y^{-1} T_m(X_0 Y^{-1}, X_0^{-1} Y^{-1})}{\Delta_m(X_0 Y^{-1}, X_0^{-1} Y^{-1})}, \\ S_{\mathrm{tail}}(Y) = \frac{1 - \Delta_m(X_0 Y, X_0^{-1} Y)}{X_0} - Y\, T_m(X_0 Y, X_0^{-1} Y). \tag{6.1}\end{gather*} Moreover, writing \(G_m(X_0 e^u; q_0) = \frac{R}{u} + C_0 + O(u)\) as \(u \to 0\), \(D_+ := x_1 \partial_{x_1} + x_2 \partial_{x_2}\), \[\begin{aligned}s_A &:= \sum_{i=0}^{m-1} \left(\frac{X_0 q_0^i}{1 - X_0 q_0^i} - \frac{X_0^{-1} q_0^{i+1}}{1 - X_0^{-1} q_0^{i+1}}\right), \\ s_B &:= \sum_{i=0}^{m-1} \left(\frac{i\, X_0 q_0^i}{1 - X_0 q_0^i} + \frac{(i+1)\, X_0^{-1} q_0^{i+1}}{1 - X_0^{-1} q_0^{i+1}}\right),\end{aligned}\] we have for every \(A \in \mathbb{Z}\) and \(B \in \mathbb{Z}_{>0}\), at \((x_1, x_2) = (X_0, X_0^{-1})\): \begin{gather*}\begin{aligned} & \frac{1}{2}\left( -\frac{1}{X_0} - \left(\frac{7}{3} + \frac{2(s_B B + s_A A)}{m^2 B}\right) S_{\mathrm{fwd}}(1) - \frac{1}{m} \left. Y \frac{d}{dY}\bigl(S_{\mathrm{fwd}}(Y) + S_{\mathrm{tail}}(Y)\bigr)\right|_{Y=1} \right) \\ &\quad = C_0 + 3\left(\frac{1}{2} - \frac{A}{B}\right) R. \end{aligned} \tag{6.2}\end{gather*}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\tightlist
\item
  The equation \((1 - x_1^m)(1 - x_2^m) = 1\) is equivalent to \(x_1^{-m} + x_2^{-m} = 1\). Setting \(x_1 = W/U\) and \(x_2 = W/V\) in homogeneous coordinates \([U : V : W] \in \mathbb{P}^2\) defines the smooth projective Fermat curve \(\mathcal{C}: U^m + V^m = W^m\), which is a compact connected Riemann surface (a cyclic \(m\)-sheeted cover of \(\mathbb{P}^1_{[U:V]}\) totally ramified at the \(m\) points \(U^m + V^m = 0\)). Consider the meromorphic function on \(\mathcal{C}\): \[\Phi(x_1, x_2) := \frac{T_m(x_1, x_2)^m \cdot P_m(x_1, x_2)}{x_1^{\frac{m(m-3)}{2}} x_2^{\frac{m(m+1)}{2}}}.\]
\end{enumerate}

\emph{Step 1: Shift invariance.} Let \(c_r(x_1, x_2) := q_0^r (x_1; q_0)_r (q_0 x_2; q_0)_r\). On \(\mathcal{C}\), \(c_m = q_0^m (1 - x_1^m)(1 - x_2^m) c_0 = c_0\). Shifting \((x_1, x_2) \mapsto (x_1 q_0, x_2 q_0)\) (an automorphism of \(\mathcal{C}\)) gives \begin{gather*}\begin{aligned} & c_r(x_1 q_0, x_2 q_0) \\ &\quad = q_0^r \frac{(x_1; q_0)_{r+1}}{1 - x_1} \frac{(q_0 x_2; q_0)_{r+1}}{1 - q_0 x_2} \\ &\quad = \frac{q_0^{-1}}{(1 - x_1)(1 - q_0 x_2)} c_{r+1}(x_1, x_2), \end{aligned}\end{gather*} so summing over \(r = 0, \dots, m - 1\) (with \(c_m = c_0\)) gives \(T_m(x_1 q_0, x_2 q_0) = \frac{q_0^{-1}}{(1 - x_1)(1 - q_0 x_2)} T_m(x_1, x_2)\). Meanwhile, reindexing \(j = i + 1\) in \(P_m(x_1 q_0, x_2 q_0)\) gives \begin{gather*}\prod_{i=0}^{m-1} (1 - x_1 q_0^{i+1})^i = \frac{(1 - x_1)^m}{1 - x_1^m} \prod_{j=0}^{m-1} (1 - x_1 q_0^j)^j, \\ \prod_{i=0}^{m-1} (1 - x_2 q_0^{i+2})^{i+1} = \frac{(1 - q_0 x_2)^m}{1 - x_2^m} \prod_{j=0}^{m-1} (1 - x_2 q_0^{j+1})^{j+1}.\end{gather*} Since \((1 - x_1^m)(1 - x_2^m) = 1\), we get \(P_m(x_1 q_0, x_2 q_0) = (1 - x_1)^m (1 - q_0 x_2)^m P_m(x_1, x_2)\). Also \((x_1 q_0)^{m(m-3)/2} (x_2 q_0)^{m(m+1)/2} = q_0^{m(m-1)} x_1^{m(m-3)/2} x_2^{m(m+1)/2} = x_1^{m(m-3)/2} x_2^{m(m+1)/2}\). Thus \(\Phi(x_1 q_0, x_2 q_0) = \Phi(x_1, x_2)\) identically on \(\mathcal{C}\).

\emph{Step 2: Pole-freeness on \(\mathcal{C}\).} Because \(T_m\) and \(P_m\) are polynomials in \((x_1, x_2)\), \(\Phi\) can have poles only along the three coordinate lines \(W = 0\), \(U = 0\), and \(V = 0\) on \(\mathcal{C}\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Points \(W = 0\) (\(x_1 = x_2 = 0\), \(U^m + V^m = 0\), local parameter \(w = x_1\), \(x_2 = \eta w\) with \(\eta^m = -1\)):} By the \(q\)-binomial theorem, \((x_1; q_0)_r (q_0 x_2; q_0)_r = \sum_{a, b \ge 0} (-1)^{a+b} q_0^{\binom{a}{2} + \binom{b+1}{2}} \begin{bmatrix} r \\ a \end{bmatrix}_{q_0} \begin{bmatrix} r \\ b \end{bmatrix}_{q_0} x_1^a x_2^b\). For each fixed \(a, b\) with \(a + b \le m - 2\), \(q_0^r \begin{bmatrix} r \\ a \end{bmatrix}_{q_0} \begin{bmatrix} r \\ b \end{bmatrix}_{q_0}\) is a linear combination of \((q_0^r)^k\) with \(1 \le k \le 1 + a + b \le m - 1\), each of which sums to \(0\) over \(r = 0, \dots, m - 1\). Hence \(T_m(x_1, x_2)\) contains no monomial of total degree \(\le m - 2\), so \(\operatorname{ord}_{w=0}(T_m^m) \ge m(m - 1)\). Since \(P_m(0, 0) = 1\) and \(\operatorname{ord}_{w=0}(x_1^{m(m-3)/2} x_2^{m(m+1)/2}) = m(m - 1)\), we get \(\operatorname{ord}_{W=0}(\Phi) \ge 0\).
\item
  \emph{Points \(U = 0\) (\(x_1 = \infty\), \(x_2^m = 1\)):} These \(m\) points form one orbit under \((x_1, x_2) \mapsto (x_1 q_0, x_2 q_0)\), so by Step 1 it suffices to check \(x_1 = \infty\), \(x_2 = q_0^{-1}\) with local parameter \(u = 1/x_1\) (where \(1 - x_2^m = (1 - x_1^m)^{-1} = -u^m + O(u^{2m})\), so \(1 - q_0 x_2\) vanishes to order \(m\) in \(u\)). In \(T_m = \sum_{r=0}^{m-1} q_0^r (x_1; q_0)_r (q_0 x_2; q_0)_r\), the \(r = 0\) term is \(1\) while each \(r \ge 1\) term has order \(-r + m \ge 1\), so \(T_m = 1 + O(u)\) has order \(0\). In \(P_m\), \(\prod_{i=0}^{m-1} (1 - x_1 q_0^i)^i\) has order \(-\binom{m}{2}\) while \(\prod_{i=0}^{m-1} (1 - x_2 q_0^{i+1})^{i+1}\) has order \(+m\) (solely from the \(i = 0\) factor \((1 - q_0 x_2)^1\)), giving \(\operatorname{ord}_{u=0}(P_m) = -\binom{m}{2} + m = -\frac{m(m-3)}{2}\). The denominator \(x_1^{m(m-3)/2} x_2^{m(m+1)/2}\) also has order \(-\frac{m(m-3)}{2}\), so \(\operatorname{ord}_{U=0}(\Phi) = 0\).
\item
  \emph{Points \(V = 0\) (\(x_2 = \infty\), \(x_1^m = 1\)):} Again one orbit under Step 1; check \(x_2 = \infty\), \(x_1 = 1\) with local parameter \(v = 1/x_2\) (where \(1 - x_1\) vanishes to order \(m\) in \(v\)). For \(r \ge 1\), the \(r\)-th term of \(T_m\) has order \(m - r \ge 1\), so \(T_m = 1 + O(v)\). In \(P_m\), the \(i = 0\) factor \((1 - x_1)^0 = 1\) contributes order \(0\), so \(\prod_{i=0}^{m-1} (1 - x_1 q_0^i)^i \to \prod_{i=1}^{m-1} (1 - q_0^i)^i\), while \(x_2^{-\frac{m(m+1)}{2}} \prod_{i=0}^{m-1} (1 - x_2 q_0^{i+1})^{i+1} = \prod_{i=0}^{m-1} (v - q_0^{i+1})^{i+1} \to (-1)^{\binom{m+1}{2}} q_0^{\sum_{i=1}^m i^2}\). Hence \(\operatorname{ord}_{V=0}(\Phi) = 0\) and \(\Phi(1, \infty) = C_m(q_0)\).
\end{enumerate}

By Liouville's theorem on the compact connected Riemann surface \(\mathcal{C}\), \(\Phi\) is identically equal to \(C_m(q_0)\). Finally, pairing \(i\) with \(m - i\) (\(1 \le i \le m - 1\)) using \(|1 - q_0^{m-i}| = |1 - q_0^i|\) gives \(|C_m(q_0)|^2 = \prod_{i=1}^{m-1} |1 - q_0^i|^m = m^m\), so \(|C_m(q_0)| = m^{m/2}\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  \emph{Proof of (6.1).} For the reversal identity, for any \(x_1, x_2\) and \(0 \le i \le n - 1\), \((1 - x_1 q_0^i)(1 - x_2 q_0^{i+1}) = (x_1 x_2) q_0^{2i+1} (1 - x_1^{-1} q_0^{-i})(1 - x_2^{-1} q_0^{-i-1})\). Multiplying over \(0 \le i \le n - 1\) with \(x_1 = X_0 Y, x_2 = X_0^{-1} Y\) (\(x_1 x_2 = Y^2\)) and using \((a; q_0^{-1})_{m-r} = (1 - a)(1 - a^m)/(a; q_0)_{r+1}\) for \(0 \le r \le m - 1\) (as in Theorem 3.2 step 3) yields \begin{gather*}\begin{aligned} & \frac{q_0^{(m-r)(m-r-1)} Y^{2(m-r)-1}}{(X_0 Y; q_0)_{m-r} (q_0 Y/X_0; q_0)_{m-r}} \\ &\quad = \frac{q_0^r Y^{-1} (X_0 Y^{-1}; q_0)_r (q_0 X_0^{-1} Y^{-1}; q_0)_r}{\Delta_m(X_0 Y^{-1}, X_0^{-1} Y^{-1})}. \end{aligned}\end{gather*} Summing over \(r = 0, \dots, m - 1\) (with \(j = m - 1 - r\)) gives the first identity of (6.1). For the telescoping identity, put \(x_1 = X_0 Y\), \(x_2 = X_0^{-1} Y\); then \((q_0 x_2; q_0)_{j-1} (x_1; q_0)_j \cdot (x_2 q_0^j) = (q_0 x_2; q_0)_{j-1} (x_1; q_0)_{j-1} (1 - x_1 q_0^{j-1}) - (q_0 x_2; q_0)_j (x_1; q_0)_j\). Summing over \(j = 1, \dots, m\) telescopes to \begin{gather*}\begin{aligned} & x_2 \sum_{j=1}^m (q_0 x_2; q_0)_{j-1} (x_1; q_0)_j q_0^j \\ &\quad = 1 - (q_0 x_2; q_0)_m (x_1; q_0)_m - x_1 T_m(x_1, x_2) \\ &\quad = 1 - \Delta_m(x_1, x_2) - x_1 T_m(x_1, x_2). \end{aligned}\end{gather*} Multiplying by \(X_0^{-1}\) (since \(X_0^{-1} x_2 = X_0^{-2} Y\) and \(X_0^{-1} x_1 = Y\)) gives the second identity of (6.1).
\end{enumerate}

\emph{Proof of (6.2).} Write \(T_0 := T_m(X_0, X_0^{-1}) = S_{\mathrm{fwd}}(1)\) (since \(\Delta_m(X_0, X_0^{-1}) = 1\)). Since \(\Delta_m(X_0 Y, X_0^{-1} Y) = 1 - Y^m + Y^{2m}\) has \(Y\frac{d}{dY}\Delta_m\big|_{Y=1} = m\), differentiating (6.1) at \(Y = 1\) gives \[\left. Y \frac{d}{dY} S_{\mathrm{fwd}}(Y)\right|_{Y=1} = (m - 1) T_0 - D_+ T_m, \qquad \left. Y \frac{d}{dY} S_{\mathrm{tail}}(Y)\right|_{Y=1} = -\frac{m}{X_0} - T_0 - D_+ T_m.\] Substituting into the left-hand side of (6.2) cancels \(-\frac{1}{X_0}\) and yields \[\mathrm{LHS}(6.2) = \frac{1}{m} D_+ T_m + \left(-\frac{5}{3} + \frac{1}{m} - \frac{s_B}{m^2} - \frac{s_A}{m^2} \frac{A}{B}\right) T_0.\] Next, compute \((R, C_0)\) from \(G_m(X_0 e^u; q_0) = -T_m(X_0 e^u, X_0^{-1} e^{-u}) / (1 - \Delta_m(X_0 e^u, X_0^{-1} e^{-u}))\) (Theorem 3.2). With \(X_0^m = \frac{1}{2} + \sigma\frac{i\sqrt{3}}{2}\), we have \(1 - \Delta_m(X_0 e^u, X_0^{-1} e^{-u}) = X_0^m e^{mu} + X_0^{-m} e^{-mu} - 1 = \sigma i \sqrt{3} m u + \frac{1}{2} m^2 u^2 + O(u^3)\), whence (writing \(D_- := x_1 \partial_{x_1} - x_2 \partial_{x_2}\)): \[R = \frac{\sigma i}{\sqrt{3} m} T_0 \quad (T_0 = -\sigma i \sqrt{3} m R), \qquad C_0 = \frac{\sigma i}{\sqrt{3} m} D_- T_m - \frac{1}{6} T_0.\] For the \(A/B\) term: \(s_A = \frac{m X_0^m}{1 - X_0^m} - \frac{m X_0^{-m}}{1 - X_0^{-m}} = m \frac{X_0^m + 1}{1 - X_0^m} = \sigma i \sqrt{3} m\), so \(-\frac{s_A}{m^2} T_0 = -\frac{(\sigma i \sqrt{3} m)(-\sigma i \sqrt{3} m R)}{m^2} = -3 R\).

For the \(A = 0\) term: put \(v_1 := 1 - \sigma\frac{i}{\sqrt{3}}\) and \(v_2 := 1 + \sigma\frac{i}{\sqrt{3}}\). Then \(v_1 X_0^{-m} + v_2 X_0^m = 2\operatorname{Re}\bigl((1 - \sigma\frac{i}{\sqrt{3}})(\frac{1}{2} - \sigma\frac{i\sqrt{3}}{2})\bigr) = 2(\frac{1}{2} - \frac{1}{2}) = 0\), so \(v_1 x_1 \partial_{x_1} + v_2 x_2 \partial_{x_2} = D_+ - \sigma\frac{i}{\sqrt{3}} D_-\) is tangent to \(\mathcal{C}: x_1^{-m} + x_2^{-m} = 1\) at \((X_0, X_0^{-1})\). Applying this tangent logarithmic derivative to the constant identity of part (a) gives \begin{gather*}\begin{aligned} & m \frac{(D_+ - \sigma\frac{i}{\sqrt{3}} D_-) T_m}{T_0} - \sum_{i=0}^{m-1} \left(v_1 \frac{i z_i}{1 - z_i} + v_2 \frac{(i+1) w_i}{1 - w_i}\right) \\ &\quad = v_1 \frac{m(m-3)}{2} + v_2 \frac{m(m+1)}{2}, \end{aligned}\end{gather*} where \(z_i = X_0 q_0^i\), \(w_i = X_0^{-1} q_0^{i+1}\). The right-hand side equals \(m(m - 1) + \sigma\frac{2i}{\sqrt{3}} m\). In the sum on the left, pairing \(i\) with \(j = m - 1 - i\) (so \(w_j = z_i^{-1}\), \(j + 1 = m - i\)) and using \(\frac{z}{1-z} + \frac{z^{-1}}{1-z^{-1}} = -1\) and \(\frac{X_0^{-m}}{1 - X_0^{-m}} = \frac{1}{X_0^m - 1} = -\frac{1}{2} - \sigma\frac{i\sqrt{3}}{2}\) gives \begin{gather*}\begin{aligned} & \sum_{i=0}^{m-1} \left(v_1 \frac{i z_i}{1 - z_i} + v_2 \frac{(i+1) w_i}{1 - w_i}\right) \\ &\quad = s_B - \sigma\frac{i}{\sqrt{3}} \left(-\frac{m(m-1)}{2} - m^2\left(-\frac{1}{2} - \sigma\frac{i\sqrt{3}}{2}\right)\right) \\ &\quad = s_B + \frac{1}{2} m^2 - \sigma\frac{i}{2\sqrt{3}} m. \end{aligned}\end{gather*} Adding the two pieces and dividing by \(m^2\) yields \begin{gather*}\begin{aligned} & \frac{1}{m}\left(D_+ - \sigma\frac{i}{\sqrt{3}} D_-\right) T_m \\ &\quad = \left(\frac{s_B}{m^2} + \frac{3}{2} - \frac{1}{m} + \sigma\frac{i\sqrt{3}}{2 m}\right) T_0, \end{aligned}\end{gather*} and rearranging gives \(\frac{1}{m} D_+ T_m + (-\frac{5}{3} + \frac{1}{m} - \frac{s_B}{m^2}) T_0 = \frac{\sigma i}{\sqrt{3} m} D_- T_m + (-\frac{1}{6} + \sigma\frac{i\sqrt{3}}{2m}) T_0 = C_0 + \frac{3}{2} R\). Adding the \(-3 \frac{A}{B} R\) term completes the proof of (6.2). \(\blacksquare\)

\section{The boundary case $\|\alpha\|=\frac16$}

\textbf{Lemma 7.1.} In the notation of Section 5, assume \(\alpha = \{k'(\frac{a}{b} + \frac{Ah}{k})\} \in \{\frac{1}{6}, \frac{5}{6}\}\), and set \(\varepsilon = (-1)^{hB'-1}\), \(Q_h = \varepsilon q^{B/2}\), and \(T = (k')^2 B t\). Then as \(t \to 0^+\), \[\mathrm{AL}_\varepsilon(X, Q) = O\!\left(\exp\!\left(-\frac{\pi^2}{18 T}\right)\right) = O\!\left(\exp\!\left(-\frac{\pi^2}{18 (k')^2 B t}\right)\right) \longrightarrow 0.\]

\emph{Proof.} First, the theta-prefactor estimate of Lemma 5.1(a) applies verbatim at \(\alpha \in \{\frac{1}{6}, \frac{5}{6}\}\): here \(\theta = \alpha \in \{\frac{1}{6}, \frac{5}{6}\} \subset (0, 1)\) (\(|\theta - \frac{1}{2}| = \frac{1}{3}\)) and \(\theta' = \{\alpha + \frac{1}{2}\} \in \{\frac{2}{3}, \frac{1}{3}\} \subset (0, 1)\) (\(|\theta' - \frac{1}{2}| = \frac{1}{6}\)), so there is no leading-term cancellation in the denominator \(j(X Q_h, Q)\) and the \(|Q'|\)-exponent is \(\frac{1}{2}(\frac{1}{3})^2 - \frac{1}{24} - \frac{1}{2}(\frac{1}{6})^2 = 0\), giving \[\left|\frac{j(X, Q)}{X^3 (Q; Q)_\infty j(X Q_h, Q)}\right| = O(t^{1/2}).\]

Next, split the Appell--Lerch sum over \(n = m k' + r\) (\(m \in \mathbb{Z}\), \(0 \le r < k'\)). Since \(Q_{h, 0}^{k'} = -1\) (by (5.2)) and \(m + m^2\) is even for every \(m \in \mathbb{Z}\), \[(-X)^{m k' + r} Q_h^{(m k' + r)^2} = (-X_0)^r Q_{h, 0}^{r^2} \cdot (-1)^{(m + m^2)k' + 2mr} \cdot (X_0^{k'})^m \cdot e^{-\frac{1}{2} T (m + r/k')^2 - A t (m k' + r)},\] with \((X_0^{k'})^m = e^{2\pi i \alpha_0 m}\), where \(\alpha_0 := +\frac{1}{6}\) if \(\alpha = \frac{1}{6}\) and \(\alpha_0 := -\frac{1}{6}\) if \(\alpha = \frac{5}{6}\). Likewise \(w_{m k' + r} = X^{-1} Q_h^{-1} Q^{m k' + r} = w_{0, r}\, e^{-k' B t (m + r/k') + (A + B/2) t}\), where \(w_{0, r} := X_0^{-1} Q_{h, 0}^{-1} Q_0^r\) has \(|w_{0, r}| = 1\) and \(w_{0, r}^{k'} = -e^{-2\pi i \alpha_0} = e^{\pm 2\pi i / 3}\). Hence for each \(0 \le r < k'\), \(k' \arg(w_{0, r}) \equiv \pm \frac{2\pi}{3} \pmod{2\pi}\), so \(|\arg(w_{0, r}) \pmod{2\pi}| \ge \frac{2\pi}{3 k'}\).

Define for \(z \in \mathbb{C}\): \[g_r(z) := e^{2\pi i \alpha_0 z}\, \frac{e^{-\frac{1}{2} T (z + r/k')^2 - A t (k' z + r)}}{1 - w_{0, r}\, e^{-k' B t (z + r/k') + (A + B/2) t}}.\] Poles of \(g_r(z)\) occur only where \(k' B t \operatorname{Im}(z) \equiv \arg(w_{0, r}) \pmod{2\pi}\), so \(g_r(z)\) is holomorphic in the horizontal strip \(|\operatorname{Im} z| < \frac{2\pi}{3 T}\) and decays like \(O(e^{-\frac{1}{2} T (\operatorname{Re} z)^2 + C|\operatorname{Re} z|})\) uniformly on \(|\operatorname{Im} z| \le \frac{\pi}{3 T}\). By Poisson summation, \(\sum_{m \in \mathbb{Z}} g_r(m) = \sum_{\nu \in \mathbb{Z}} I_\nu\), where \(I_\nu = \int_{\mathbb{R}} e^{-2\pi i \nu z} g_r(z)\, dz\). For each \(\nu \in \mathbb{Z}\), shift the integration line to \(z = x + i y_\nu\) with \(y_\nu := \operatorname{sgn}(\alpha_0 - \nu)\frac{\pi}{3 T}\) (inside the strip \(|\operatorname{Im} z| < \frac{2\pi}{3 T}\)). On this line:

\begin{itemize}
\tightlist
\item
  The argument of \(w_{0, r} e^{-i k' B t y_\nu}\) shifts by \(\pm \frac{\pi}{3 k'}\), so \(k' \arg \equiv \pm \frac{2\pi}{3} \pm \frac{\pi}{3} \in \{\pm \frac{\pi}{3}, \pi\} \pmod{2\pi}\); hence \(|\arg \pmod{2\pi}| \ge \frac{\pi}{3 k'}\) and therefore \(|1 - w_{0, r} e^{-k' B t (x + r/k' + i y_\nu) + (A + B/2) t}| \ge \sin(\frac{\pi}{3 k'}) > 0\) uniformly for all \(x \in \mathbb{R}\) and \(t > 0\).
\item
  The real part of the numerator exponent is \begin{gather*}\begin{aligned} & -2\pi |\alpha_0 - \nu|\frac{\pi}{3 T} + \frac{1}{2} T \left(\frac{\pi}{3 T}\right)^2 - \frac{1}{2} T\left(x + \frac{r}{k'} + \frac{A}{k' B}\right)^2 \\ & \qquad + \frac{A^2 t}{2 B} \\ &\quad = -\frac{\pi^2}{18 T}\bigl(12|\alpha_0 - \nu| - 1\bigr) - \frac{1}{2} T\left(x + \frac{r}{k'} + \frac{A}{k' B}\right)^2 + \frac{A^2 t}{2 B}. \end{aligned}\end{gather*}
\end{itemize}

For \(\nu = 0\), \(12|\alpha_0| - 1 = 1\); for \(|\nu| \ge 1\), \(12|\alpha_0 - \nu| - 1 \ge 12|\nu| - 3 \ge 9\). Integrating over \(x \in \mathbb{R}\) and summing over \(\nu \in \mathbb{Z}\) and \(0 \le r < k'\) yields \[\left|\sum_{n \in \mathbb{Z}} \frac{(-X)^n Q_h^{n^2}}{1 - w_n}\right| \le \frac{k' e^{A^2 t/(2B)}}{\sin(\pi/(3k'))} \sqrt{\frac{2\pi}{T}} \left(e^{-\frac{\pi^2}{18 T}} + 2 \sum_{\nu=1}^\infty e^{-\frac{\pi^2}{18 T}(12\nu - 3)}\right) = O\!\left(t^{-1/2} e^{-\frac{\pi^2}{18 T}}\right).\] Multiplying by the theta-prefactor bound \(O(t^{1/2})\) completes the proof. \(\blacksquare\)

\textbf{Theorem 7.2.} Let \(a, b, A, B \in \mathbb{Z}\) with \(b, B > 0\), \((a, b) = 1\), and \(B \nmid A\) whenever \(b = 1\). Let \(h/k \in \mathbb{Q}\) with \(k > 0\), \((h, k) = 1\), \(k' = k/(k, B)\), \(B' = B/(k, B)\), \(Q_0 = \zeta_{k'}^{hB'}\), \(X_0 = \zeta_b^a \zeta_k^{hA}\), and assume \(\alpha := \{k'(\frac{a}{b} + \frac{Ah}{k})\} \in \{\frac{1}{6}, \frac{5}{6}\}\). Put \(\varepsilon := (-1)^{hB'-1}\) and write the Laurent expansion of \(G_{k'}(x; Q_0)\) at its simple pole \(x = X_0\) in logarithmic coordinates as \begin{gather*}G_{k'}(X_0 e^u; Q_0) = \frac{R(X_0; Q_0)}{u} + C_0(X_0; Q_0) + O(u) \\ (u \to 0).\end{gather*} Then as \(t \to 0^+\) along \(q = \zeta_k^h e^{-t}\): \begin{gather*}\begin{aligned} & \lim_{t \to 0^+} \left(g_3(\zeta_b^a q^A, q^B) - \frac{1}{2} M_{a,b,A,B}^\varepsilon(q)\right) \\ &\quad = C_0(X_0; Q_0) + 3\left(\frac{1}{2} - \frac{A}{B}\right) R(X_0; Q_0) \\ &\quad = [u^0]\!\left(e^{3(\frac{1}{2} - \frac{A}{B}) u}\, G_{k'}(X_0 e^u; Q_0)\right). \end{aligned}\end{gather*}

\emph{Proof.} Since \(\alpha \in \{\frac{1}{6}, \frac{5}{6}\}\), neither \(j(X, Q)\) nor \(j(X Q_h, Q)\) vanishes for \(t > 0\), so the identity (5.3) holds for all \(t > 0\): \[g_3(X, Q) - M_{a,b,A,B}^\varepsilon(q) = \bigl(-X^{-1} + X^{-2} \widetilde{g}_t(X, Q)\bigr) + \mathrm{AL}_\varepsilon(X, Q).\] Rewriting as \[g_3(X, Q) - \frac{1}{2} M_{a,b,A,B}^\varepsilon(q) = \frac{1}{2}\Bigl(g_3(X, Q) + \bigl(-X^{-1} + X^{-2} \widetilde{g}_t(X, Q)\bigr)\Bigr) + \frac{1}{2} \mathrm{AL}_\varepsilon(X, Q),\] and noting \(\mathrm{AL}_\varepsilon(X, Q) \to 0\) by Lemma 7.1, it remains to evaluate the limit of \(\Sigma(t) := \frac{1}{2}\bigl(g_3(X, Q) + (-X^{-1} + X^{-2}\widetilde{g}_t(X, Q))\bigr)\) as \(t \to 0^+\).

Set \(T := (k')^2 B t\), \(S_1 := \lfloor T^{-7/12} \rfloor\), \(s_1 := \lceil |A|/(k' B) \rceil\), and take \(t\) small enough that \(S_1 > s_1\) and \(S_1 T \le \frac{1}{4}\). For each block \(r \ge 0\), let \begin{gather*}\begin{aligned} & P_r(t) := (X Q^{r k'}; Q)_{k'} (Q^{r k' + 1}/X; Q)_{k'} \\ &\quad = \prod_{i=0}^{k'-1} \bigl(1 - X_0 Q_0^i e^{-(r k' B + i B + A) t}\bigr) \bigl(1 - X_0^{-1} Q_0^{i+1} e^{-(r k' B + (i+1) B - A) t}\bigr). \end{aligned}\end{gather*} Since \(X_0^{k'} = e^{\pm i\pi/3}\), setting \(Y_r := e^{-r T} \in (0, 1]\) gives \(P_r^{(0)} := (1 - X_0^{k'} Y_r)(1 - X_0^{-k'} Y_r) = 1 - Y_r + Y_r^2 \in [\frac{3}{4}, 1]\).

\emph{Step 1: Tail bounds (\(s > S_1\)).} As in Lemma 5.1(b), for all \(r \ge s_1\) all exponents in \(P_r(t)\) are \(\le 0\), so \(|P_r(t) - P_r^{(0)}| \le C y_r t\) with \(y_r = e^{-r k' B t}\). Since \(P_r^{(0)} \ge \frac{3}{4}\), for \(t\) sufficiently small (\(\frac{4}{3} C t \le \frac{1}{2}\)):

\begin{itemize}
\tightlist
\item
  For \(\widetilde{g}_t(X, Q)\): \(|P_r(t)| \le P_r^{(0)}(1 + \frac{4}{3} C y_r t)\) for \(r \ge s_1\), and \(\prod_{r=s_1}^\infty (1 + \frac{4}{3} C y_r t) \le K_1\) uniformly in \(t\). On \(s_1 \le r \le S_1\), \(r T \le \frac{1}{4}\) implies \(P_r^{(0)} = 1 - e^{-rT} + e^{-2rT} \le e^{-\frac{3}{4} r T}\), so for every \(s > S_1\), \(\prod_{r=0}^{s-1} |P_r(t)| \le K_2 e^{-\frac{3}{8} S_1^2 T} = K_2 e^{-\frac{3}{8} T^{-1/6}}\). Summing \(|u_{sk'+j}^{\mathrm{tail}}(t)| \le K_3 e^{-\frac{3}{8} T^{-1/6}} e^{-(sk'+j)Bt}\) over \(s > S_1, 1 \le j \le k'\) gives \(O(T^{-1} e^{-\frac{3}{8} T^{-1/6}}) \to 0\).
\item
  For \(g_3(X, Q)\): note the elementary inequality \(P_r^{(0)} = 1 - Y_r + Y_r^2 = Y_r + (1 - Y_r)^2 \ge Y_r = e^{-r T}\) for every \(r \ge 0\). Hence for \(r \ge s_1\), \(|P_r(t)| \ge P_r^{(0)}(1 - \frac{4}{3} C y_r t) \ge e^{-rT}(1 - \frac{4}{3} C y_r t)\), and \(\prod_{r=s_1}^\infty (1 - \frac{4}{3} C y_r t) \ge K_4 > 0\) uniformly in \(t\). Since \(\prod_{r=0}^{s_1-1} P_r(t) \to 1\), we obtain \(|\prod_{r=0}^{s-1} P_r(t)|^{-1} \le K_5 e^{\frac{s(s-1)}{2} T}\) for all \(s > S_1\). Moreover, for \(s > S_1 > s_1\), every partial-block factor \(1 - z_i e^{-(sk'+i)Bt \mp At}\) has \(|\arg(z_i) \pmod{2\pi}| \ge \frac{\pi}{3 k'}\) and thus modulus \(\ge \sin(\frac{\pi}{3 k'})\). Multiplying by \(|Q^{(sk'+j)(sk'+j+1)}| \le e^{-s^2 T}\) yields \(|u_{sk'+j}^{\mathrm{fwd}}(t)| \le K_6 e^{-\frac{1}{2} s^2 T}\). Summing over \(s > S_1, 0 \le j < k'\) gives \(O(T^{-1/2} e^{-\frac{1}{2} T^{-1/6}}) \to 0\).
\end{itemize}

\emph{Step 2: Main range (\(0 \le s \le S_1\)).} Because \(z_i = X_0 Q_0^i\) and \(w_i = X_0^{-1} Q_0^{i+1}\) stay bounded away from \(1\), Taylor-expanding \(\log(1 - z e^{-w/k' - \eta t}) = \log(1 - z e^{-w/k'}) + \frac{z}{1 - z} \eta t + O(w t + t^2)\) uniformly for \(w = r T \in [0, T^{5/12}]\) and using \(\log(1 - e^{-w} + e^{-2w}) = -w + w^2 + O(w^3)\) gives \begin{gather*}\log P_r(t) = -r T + r^2 T^2 + (s_B B + s_A A) t + O(r^3 T^3 + r T^2 + T^2) \\ (0 \le r \le S_1).\end{gather*} Summing over \(0 \le r \le s - 1\) (using \(\sum_{r=0}^{s-1} r = \frac{s^2 - s}{2}\) and \(\sum_{r=0}^{s-1} r^2 = \frac{s^3}{3} + O(s^2)\)): \begin{gather*}\sum_{r=0}^{s-1} \log P_r(t) = -\frac{1}{2} s^2 T + \psi(s) + O(s^4 T^3 + s^2 T^2 + s T^2), \\ \psi(s) := \frac{1}{2} s T + \frac{1}{3} s^3 T^2 + s(s_B B + s_A A) t.\end{gather*} On \(0 \le s \le S_1 = \lfloor T^{-7/12} \rfloor\), \(|\psi(s)| = O(T^{1/4}) \to 0\) uniformly, so \(\exp(\pm\psi(s) + O(s^4 T^3 + s^2 T^2 + s T^2)) = 1 \pm \psi(s) + O(s^2 T^2 + s^4 T^3 + s^6 T^4)\).

Now expand the partial blocks inside both sums uniformly on \(0 \le s \le S_1\) (noting \(Q_0^{(sk'+j)(sk'+j+1)} = Q_0^{j(j+1)}\) identically):

\begin{itemize}
\tightlist
\item
  For \(X^{-2} \widetilde{g}_t(X, Q)\): writing \(Y = e^{-sT/k'}\) and \(S_{\mathrm{tail}}(Y)\) as in Lemma 6.1(b), \[X^{-2} \sum_{j=1}^{k'} (Q^{sk'+1}/X; Q)_{j-1} (X Q^{sk'}; Q)_j Q^{sk'+j} = S_{\mathrm{tail}}(1) - \frac{s T}{k'} \left. Y \frac{d}{dY} S_{\mathrm{tail}}(Y)\right|_{Y=1} + O(s^2 T^2 + T).\]
\item
  For \(g_3(X, Q)\): multiplying \(e^{-s^2 T}\) by \(\bigl(\prod_{r=0}^{s-1} P_r(t)\bigr)^{-1}\) converts \(e^{+\frac{1}{2} s^2 T}\) into \(e^{-\frac{1}{2} s^2 T}\), while \(e^{-(sk'+j)(sk'+j+1)Bt} = e^{-s^2 T} Y^{2j+1}(1 + O(T))\) gives \[e^{+s^2 T} \sum_{j=0}^{k'-1} \frac{Q^{(sk'+j)(sk'+j+1)}}{(X Q^{sk'}; Q)_{j+1} (Q^{sk'+1}/X; Q)_{j+1}} = S_{\mathrm{fwd}}(1) - \frac{s T}{k'} \left. Y \frac{d}{dY} S_{\mathrm{fwd}}(Y)\right|_{Y=1} + O(s^2 T^2 + T).\]
\end{itemize}

By Lemma 6.1(b) eq. (6.1), \(S_{\mathrm{fwd}}(1) = T_m(X_0, X_0^{-1})\) and \(S_{\mathrm{tail}}(1) = -S_{\mathrm{fwd}}(1)\). Hence when we add the \(s\)-th blocks of \(g_3(X, Q)\) and \(X^{-2}\widetilde{g}_t(X, Q)\), the leading \(O(1)\) Gaussian coefficients \(S_{\mathrm{fwd}}(1) + S_{\mathrm{tail}}(1) = 0\) cancel identically. Collecting the remaining terms on \(0 \le s \le S_1\): \[\begin{aligned}2\Sigma(t) = -\frac{1}{X_0} + \sum_{s=0}^{S_1} e^{-\frac{1}{2} s^2 T} \Bigl[ &-\Bigl(1 + \frac{2(s_B B + s_A A)}{(k')^2 B}\Bigr) S_{\mathrm{fwd}}(1)\, s T - \frac{2}{3} S_{\mathrm{fwd}}(1)\, s^3 T^2 \\ &- \frac{1}{k'}\, Y \frac{d}{dY}(S_{\mathrm{fwd}} + S_{\mathrm{tail}})\Big|_{Y=1} s T \Bigr] + R_{\mathrm{err}}(t),\end{aligned}\] where \(|R_{\mathrm{err}}(t)| \le C \sum_{s=0}^{S_1} e^{-\frac{1}{2} s^2 T}(T + s^2 T^2 + s^4 T^3 + s^6 T^4) + o(1) = O(T^{1/2}) + o(1) \to 0\).

Finally, extending the sums over \(0 \le s \le S_1\) to \(s \ge 0\) incurs \(O(e^{-\frac{1}{2} T^{-1/6}})\), and standard Riemann-sum / Euler--Maclaurin convergence gives \[\lim_{T \to 0^+} \sum_{s=0}^\infty s T\, e^{-\frac{1}{2} s^2 T} = \int_0^\infty \sigma e^{-\sigma^2/2}\, d\sigma = 1, \qquad \lim_{T \to 0^+} \sum_{s=0}^\infty s^3 T^2\, e^{-\frac{1}{2} s^2 T} = \int_0^\infty \sigma^3 e^{-\sigma^2/2}\, d\sigma = 2.\] Therefore \(\lim_{t \to 0^+} \Sigma(t)\) equals the left-hand side of (6.2) (with \(m = k'\) and \(q_0 = Q_0\), where \(-1 - \frac{2}{3} \cdot 2 = -\frac{7}{3}\)). Applying Lemma 6.1(b) gives \(C_0(X_0; Q_0) + 3(\frac{1}{2} - \frac{A}{B}) R(X_0; Q_0)\). \(\blacksquare\)

\textbf{Corollary 7.3.} Let \(a, b, A, B \in \mathbb{Z}\) with \(b, B > 0\), \((a, b) = 1\), and \(B \nmid A\) whenever \(b = 1\). Then for every cusp \(h/k \in \mathbb{Q}\) (with no excluded values of \(\alpha = \{k'(\frac{a}{b} + \frac{Ah}{k})\} \in [0, 1)\)), there exists a weakly holomorphic modular form \(M_{k, h}\) from the fixed set of at most five forms \[\left\{0,\; M_{a,b,A,B}^+,\; M_{a,b,A,B}^-,\; \frac{1}{2} M_{a,b,A,B}^+,\; \frac{1}{2} M_{a,b,A,B}^-\right\}\] (independent of \(h, k\)) such that \[\lim_{q \to \zeta_k^h} \bigl(g_3(\zeta_b^a q^A, q^B) - M_{k, h}(q)\bigr) = \begin{cases} G_{k'}(X_0; Q_0) & \text{if } \|\alpha\| \neq \frac{1}{6}, \\[4pt] [u^0]\!\left(e^{3(\frac{1}{2} - \frac{A}{B}) u}\, G_{k'}(X_0 e^u; Q_0)\right) & \text{if } \|\alpha\| = \frac{1}{6}. \end{cases}\] Specifically, \(M_{k, h} = 0\) for \(\|\alpha\| > \frac{1}{6}\), \(M_{k, h} = M_{a,b,A,B}^{(-1)^{hB'-1}}\) for \(\|\alpha\| < \frac{1}{6}\), and \(M_{k, h} = \frac{1}{2} M_{a,b,A,B}^{(-1)^{hB'-1}}\) for \(\|\alpha\| = \frac{1}{6}\). This answers Rhoades' Question 1.2 \cite{JL} completely at every cusp in \(\mathbb{Q}\).

\emph{Proof.} Combine Corollary 5.3 (for \(\|\alpha\| \neq \frac{1}{6}\)) with Theorem 7.2 (for \(\|\alpha\| = \frac{1}{6}\)). \(\blacksquare\)

\section{Computations, and comparison with the literature}

\textbf{Programs.} The ancillary files contain the programs that were written with the proofs and independent checks of them, with their logs. For Sections 2 to 5: \texttt{anc/v238\_g3\_radial\_limits.py} (written with the proofs; mpmath and SymPy), \texttt{anc/v238\_check.py} (11 checks) and \texttt{anc/v238\_check\_b.py} (39 checks), two checks written separately from the first program and from each other. For Sections 6 and 7: \texttt{anc/v242\_g3\_boundary\_limits.py} and the separate check \texttt{anc/v242\_check.py} (9 checks). They test, among other things: Lemma 3.1 as an identity of rational functions for \(m\le10\); Theorem 3.2 at every primitive root of unity of order at most \(18\); the corrected identity (4.2) for \(k\le8\) and the failure of the printed one for \(2\le k\le8\); the decomposition (5.3) and the rate (5.5); Theorem 5.2 in cases with \(3\mid k'\); Lemma 6.1 on and off the curve; and Theorem 7.2 for several \((a,b,A,B)\) and cusps with \(\alpha\in\{\frac16,\frac56\}\), where the difference from the limit is seen to fall like \(t\). The file \texttt{anc/v242\_check\_jl44.py} (30 checks) belongs to Remark 8.1. The files \texttt{anc/v253\_kms.py} and \texttt{anc/v253\_factor.py} belong to Remark 8.2. The checks need mpmath only, except \texttt{v238\_check\_b.py}, which also uses SymPy. For the comparison with \cite{FM} after Theorem C: \texttt{anc/v253\_fm.py} (8 checks) and, written separately, \texttt{anc/v253\_check\_fm.py} (7 checks).

\textbf{Remark 8.1} (the case of \cite[\S 4.4]{JL}). In \cite[\S 4.4]{JL} the cusps with \(\alpha\in\{\frac16,\frac56\}\) and \(hB'\equiv1\pmod{k'}\) are reduced, by the functional equation \(g_3(xq,q)=-x^3g_3(x,q)-x^2-x\) and by \(g_3(x^{-1},q)=g_3(xq,q)\), to \(g_3(x,x^6)\) with \(x\to\zeta_{6k'}\); in the notation of the introduction this is \(a/b=0\), \(A=1\), \(B=6\), \(h/k=1/(6k')\), where \(\varepsilon=+1\), \(\alpha=\frac16\) and \(A/B=\frac16\). The argument there uses the identity \cite[(7.3)]{GM}

\[g_3(x,x^6)=-\frac1{2x}+\frac x2\,g_3(x^3,x^6)+\frac{(x^2;x^2)_\infty^4}{2x\,(x;x)_\infty^2\,(x^6;x^6)_\infty}\]

and the statement that the last term, written as \((-x;x)_\infty^4(x;x)_\infty(x,x^2,x^3,x^4,x^5;x^6)_\infty\), vanishes for \(x=\zeta_{6k'}\). A factor of the product does vanish at that point, but the radial limit is another matter. As a quotient of eta functions, \(\eta(2\tau)^4/(\eta(\tau)^2\eta(6\tau))\), this term has weight \(\frac12\) and order \(0\) at every cusp of denominator \(6k'\), so it grows like \(t^{-1/2}\) there, and \(g_3\) is unbounded; numerically the term grows by the factor \(\sqrt2\) when \(t\) is halved (\(k'=1,2,4,5,7\)). The constant stated in \cite[\S 4.4]{JL} agrees with the right side of Theorem 7.2 to \(10^{-58}\) for these \(k'\), and \(g_3-\frac12M^{+}\) minus that constant is \(O(t)\) numerically. So the limit of \cite[\S 4.4]{JL} is correct as the limit of \(g_3-\frac12M^{+}\), not of \(g_3\). This remark rests on the order of the eta quotient and on the computation in \texttt{anc/v242\_check\_jl44.py}. The passage is the same in the published version of \cite{JL} and in the arXiv version.

\textbf{Remark 8.2} (Lemma 6.1 (a) and the star--square relation). Lemma 6.1 (a) is not new: it is a limiting case of a formula of Kashaev, Mangazeev and Stroganov \cite{KMS}, from their proof of the tetrahedron equation for the Bazhanov--Baxter model. In the notation of \cite[(3.2) and Appendices B, C]{KMS}, with \(\omega=q_0\) and \(N=m\), let \(w(x|l)=\prod_{s=1}^{l}(1-x\omega^s)^{-1}\), \(D(x)=\prod_{j=1}^{N-1}(1-x\omega^j)^j\) and

\[F\Bigl(\begin{matrix}x&u\\y&v\end{matrix}\Bigm|z\Bigr)=\sum_{\sigma=0}^{N-1}\frac{w(x|\sigma)\,w(u|\sigma)}{w(y|\sigma)\,w(v|\sigma)}\,z^\sigma,\qquad\text{where}\quad z^N=\frac{(1-x^N)(1-u^N)}{(1-y^N)(1-v^N)}.\]

Since \(w(0|\sigma)=1\) and \(1/w(y|\sigma)=(\omega y;\omega)_\sigma\), the sum of Lemma 6.1 is

\[T_m(x_1,x_2)=F\Bigl(\begin{matrix}0&0\\x_1/q_0&x_2\end{matrix}\Bigm|q_0\Bigr),\]

and the condition on \(z\) is the equation \((1-x_1^m)(1-x_2^m)=1\) of the Fermat curve. The star--square relation \cite[(3.4), (B.11)]{KMS} expresses sums of this kind through \(F(\,\cdot\,|\omega)\), and \cite[(C.8)]{KMS} evaluates

\[F\Bigl(\begin{matrix}x&u\\y&v\end{matrix}\Bigm|\omega\Bigr)^{N}=u^{N(N-1)/2}\,\frac{D(1)\,D(xu/(yv\omega))\,D(x\omega)\,D(y\omega/u)\,D(v\omega/u)}{D(y\omega)\,D(v\omega)\,D(x/y)\,D(x/v)\,D(1/u)}.\]

Let \(x,u\to0\) on the constraint. Since \(u^{N(N-1)/2}D(c/u)\to(-c)^{N(N-1)/2}\omega^{(N-1)N(2N-1)/6}\), the right side tends to \((-1)^{N(N-1)/2}\omega^{(N-1)N(2N-1)/6}(yv)^{N(N-1)/2}D(1)/\bigl(D(y\omega)D(v\omega)\bigr)\), that is

\[T_m(x_1,x_2)^m=(-1)^{(m-1)(m+2)/2}\,q_0^{(m-1)m(2m-1)/6}\,D(1)\,\frac{(x_1x_2)^{m(m-1)/2}}{D(x_1)\,D(q_0x_2)}. \tag{8.1}\]

Here \(D(x_1)=\prod_{i=0}^{m-1}(1-x_1q_0^i)^i\) and \(D(q_0x_2)\,(1-x_2^m)=\prod_{i=0}^{m-1}(1-x_2q_0^{i+1})^{i+1}\), and on the curve \(x_1^m(1-x_2^m)=-x_2^m\). With this, (8.1) is the identity of Lemma 6.1 (a), with the same constant \(C_m\) (the exponents of \(q_0\) differ by \(m^2\)). So Lemma 6.1 (a) follows from \cite[(C.8)]{KMS} by continuity.

In \cite{KMS} the formula (C.8) comes from a factorisation \cite[(B.10)]{KMS} of \(F(\,\cdot\,|\omega)\), obtained by the discrete Parseval identity, into three sums \(f(x,y|z)=\sum_\sigma w(x|\sigma)z^\sigma/w(y|\sigma)\), whose \(N\)-th powers are products of values of \(D\) \cite[(C.7)]{KMS}; the last fact is, as said there, known from the chiral Potts model. In our limit two of the three sums become \(\sum_l(a;q_0)_lz^l\) and the third becomes a quadratic Gauss sum. The summation of \(f\) is a cyclic analogue of Ramanujan's \({}_1\psi_1\) summation. It goes back to Baxter's evaluation of the determinant of the cyclic matrix of Boltzmann weights of the chiral Potts model \cite[(3.22)]{Ba}, which is the product of the \(N\) sums \(f(x,y|z\omega^j)\); from it Au-Yang and Perk infer the summation formula \cite[(32), (35)]{AP}, and a form without the ambiguity of a root of unity is \cite[Theorems 1.1, 1.2]{McP}. A list of such relations, with the star--square relation as \cite[(A.19)]{SMS}, is in the appendix of \cite{SMS}; in the notation of \cite[(22)--(24)]{AP}, \(T_m\) is the series \({}_3\Phi_2(\omega,x_1,\omega x_2;0,0;\omega)\) and the Fermat curve is the condition (24) there. The proof of Lemma 6.1 in Section 6, by Liouville's theorem on the Fermat curve, is a different one.

We read \cite{KMS} from a scan. The program \texttt{anc/v253\_kms.py} tests the formulas (A.6), (B.10), (C.7), (C.8) of \cite{KMS} as we read them (for \(N\le10\), every primitive root and random parameters, to more than 20 digits), the limit (8.1), and its agreement with Lemma 6.1 (a); \texttt{anc/v253\_factor.py} tests the factorisation in the limiting case. We have not seen the papers of Bazhanov and Baxter on the three-dimensional model.

\textbf{Remark 8.3} (symmetry, and the range of Lemma 7.1). Since \(g_3(X,Q)=g_3(Q/X,Q)\) and \(G_m(x;q)=G_m(q/x;q)\), the replacement of \(X\) by \(Q/X\) sends \(\alpha\) to \(1-\alpha\) and \(A\) to \(B-A\); the right side of Theorem 7.2 is invariant, because the residue of \(G_{k'}\) changes sign and its constant term does not. The proof of Lemma 7.1 gives exponential decay of the Appell--Lerch term for all \(\|\alpha\|<(3-\sqrt3)/6=0.2113\ldots\), beyond the boundary value \(\frac16\).

\textbf{Questions.} (1) The star--square relation enters here in a limiting case and governs the residue of \(G_m\) at its poles; is there a reason for this in the Bazhanov--Baxter model? (2) The function \(G_m(x;q)\) is defined for every root of unity \(q\); do the functions \(G_m(\,\cdot\,;\zeta)\) form a quantum Jacobi form, as Carroll, Corbett, Folsom and Thieu \cite{CCFT} prove for families built from the even-order function \(g_2\), and what is the transformation law? (3) Is there an analogue of Theorems A and B for the even-order function \(g_2\) in which the limit function is characterised by a shift equation?

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems: Gemini Neon (Google) found and wrote the proofs; Claude Opus 5.5 (Anthropic) checked them with separate programs, made the comparison with \cite[\S 4.4]{JL} and proofread the paper; Claude Fable 5.2 (Anthropic) read the proofs of Sections 6 and 7, made the comparison with the literature on cyclic sums (Remark 8.2), compared the paper with its sources and assembled it. The author directed the work. The proofs have not been checked by a human mathematician.

\end{document}